\documentclass[11pt]{amsart}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.08in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\RT}{\operatorname{RT}}
\newcommand{\LTV}{\operatorname{LTV}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Mb}{\mathrm{Mb}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ii}{\mathrm i}

\newcommand{\Sp}{\mathcal S}
\newcommand{\Tp}{\mathcal T}
\newcommand{\J}{\mathcal J}
\newcommand{\KBS}{\mathcal S_{\mathrm{KB}}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\mer}{\mathfrak m}      
\newcommand{\lon}{\mathfrak l}      
\newcommand{\bT}{\mathbb T}         
\newcommand{\Bx}{\mathcal B}        
\newcommand{\Nn}{\mathcal N}        
\newcommand{\cF}{\mathcal F}        
\newcommand{\cU}{\mathcal U}        
\newcommand{\Dn}{\mathcal D}       

\begin{document}

\title[Turaev--Viro invariants for graph manifolds]{Asymptotics of
Turaev--Viro invariants for graph manifolds}
\author{Contributed by Efstratia Kalfagianni}
\thanks{This manuscript was prepared with the assistance of an AI system;
see the subsection ``Provenance and verification'' at the end of the paper.}
\date{}


\begin{abstract}
Let $X$ a compact oriented three-manifold with empty or toroidal boundary be
given. The volume conjecture of \cite[Conjecture~8.1]{DK} predicts that
the exponential growth rate of $X$ Turaev--Viro invariants, taken along
the odd levels, equals its simplicial volume.
In this paper we prove the conjecture for manifolds of zero simplicial
volume. More precisely, for every such manifold there exists a positive
even integer such that, at all sufficiently large levels obtained by adding
multiples of this integer to three, the Turaev--Viro invariants are bounded
below by an inverse power of the level. If moreover the manifold is
closed, then along the same sequence of levels its invariants are
asymptotic to a positive constant times an integer power of the level
times an even power of the logarithm of the level.
The matching upper bound is \cite[Theorem~1.1]{DK}.
As applications, using the evaluation map of \cite[Theorem~2]{GM}, we show
that the Kauffman bracket skein module of such a manifold, with
coefficients in the field of rational functions in the skein parameter,
is non-trivial, and we obtain the same lower bound for every
manifold with toroidal boundary that admits a Dehn filling of zero
simplicial volume.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The volume conjecture at zero simplicial volume}
All three-manifolds in this paper are compact and oriented. We say that a
three-manifold has \emph{toroidal boundary} if every boundary component is
a torus. Let \(X\) be a three-manifold whose boundary is empty or
toroidal. For an odd integer \(r\ge3\), called the \emph{level}, we
write \(\TV_r(X)\) for the Turaev--Viro invariant of \(X\) at the root
of unity \(\exp(2\pi\ii/r)\); the normalization is fixed in
Section~\ref{sec:tqft}. The exponential growth rate of these invariants is
measured by
\[
 \LTV(X):=\limsup_{\substack{r\to\infty\\ r\text{ odd}}}
          \frac{2\pi}{r}\log\TV_r(X),
\]
with the convention \(\log0=-\infty\).

The volume conjecture
\cite[Conjecture~8.1]{DK} relates this growth rate to the simplicial
volume \(\|X\|\) of \(X\), which we define as follows. By the
geometrization theorem, each prime summand of \(X\) has a canonical
decomposition along incompressible tori into Seifert fibered pieces and
hyperbolic pieces. The \emph{simplicial volume} \(\|X\|\) is
the sum of the hyperbolic
volumes of the hyperbolic pieces in the canonical toroidal decompositions
of the prime summands of \(X\). It is equal to the Gromov norm of \(X\)
multiplied by the volume of the regular ideal hyperbolic tetrahedron;
see \cite[Theorems~2.2 and~2.3]{DK}. The conjecture predicts that
\(\LTV(X)=\|X\|\). In this
paper we consider the manifolds of zero simplicial volume, that is, the
manifolds whose canonical toroidal decompositions have no hyperbolic
piece. For such a
manifold the upper bound of \cite[Theorem~1.1]{DK}, restated as
Theorem~\ref{thm:DK}(a) below, gives \(\LTV(X)\le0\). To prove the
conjecture it therefore suffices to establish an inverse-polynomial lower
bound for \(\TV_r(X)\) on an infinite set of levels \(r\). We obtain such a bound on the sequence of levels
\(3,3+P,3+2P,\ldots\), where \(P\) is a positive even integer that may
depend on \(X\). The lower bound is required only for sufficiently large
levels in this sequence. For functions \(f\) and \(g\) of the
level, the relation \(f(r)\sim g(r)\) along a progression means that
\(f(r)/g(r)\to1\) as \(r\to\infty\) in that progression.

\begin{theorem}\label{thm:main}
Let \(X\) be a compact oriented three-manifold with empty or toroidal
boundary and zero simplicial volume. Then there exist an even integer
\(P>0\) and a constant \(C>0\) such that, for all sufficiently large
\(r\equiv3\pmod P\),
\[
 \TV_r(X)\ge r^{-C}.
\]
In particular, \(\LTV(X)=0\).
If \(X\) is closed, then there exist \(b>0\), \(\zeta\in\Z\) and
an integer \(\ell\ge0\) such that, along the same progression,
\[
 \TV_r(X)\sim b\,r^{\zeta}(\log r)^{2\ell}.
\]
\end{theorem}

The exponent \(\zeta\) takes both signs, as the following examples show.
Let \(\eta_r=(2/\sqrt r)\sin(2\pi/r)\) be the normalization constant of
Section~\ref{sec:tqft}. For the three-sphere, \(\TV_r(S^3)=\eta_r^2\) is
asymptotic to \(16\pi^2r^{-3}\), so \(\zeta=-3\). Let \(S^2\times S^1\) be the product of the sphere with the circle, and
let \(\#\) denote the connected sum. For the connected sum
of \(n\ge1\) copies of \(S^2\times S^1\), the equality
\(\TV_r(S^2\times S^1)=1\) and the formula for connected sums
(Theorem~\ref{thm:DK}(b)) give
\[
 \TV_r\bigl(\#^n(S^2\times S^1)\bigr)=\eta_r^{-2(n-1)}
 \sim\left(\frac{r^3}{16\pi^2}\right)^{n-1},
\]
so \(\zeta=3(n-1)\). For the three-torus, regarded as the product of a
torus with a circle, the one-vertex case of Theorem~\ref{thm:glue} gives
\(\TV_r(S^1\times S^1\times S^1)=((r-1)/2)^2\), which is asymptotic to
\(r^2/4\), so \(\zeta=2\). In these examples \(\ell=0\), and the
asymptotic formula holds for all odd \(r\).

We add two comments on the statement. The integer \(P\) is even, so that
every level \(r\equiv3\pmod P\) is odd. The restriction to an arithmetic
progression comes from the proof. The sums that compute \(\TV_r(X)\) depend
on the residue of \(r\) modulo a fixed integer. A sum of the type treated
in Theorem~\ref{thm:dichotomy} can vanish at every level of one residue
class while it grows on another. The quadratic Gauss sum is an instance
(Example~\ref{ex:gauss}); there the class on which the sum vanishes
consists of even integers. The reason for choosing the residue class of three is that, for a closed
graph manifold, the gluing sum at level three has a single term of modulus
one. Theorem~\ref{thm:dichotomy} shows that cancellation to all orders
on this residue class would force the sum to vanish at every level in
the class, including level three. This is impossible, so the sum has a
nonzero leading asymptotic term. See Lemma~\ref{lem:nonvanishing}.

\subsection{Applications to skein modules and Dehn surgery}
Theorem~\ref{thm:main} has two consequences, which are proved in
Section~\ref{sec:main}.

The first concerns the Kauffman bracket skein module. For a compact
oriented three-manifold \(X\), let \(\KBS(X;\Q(A))\) denote the Kauffman
bracket skein module of \(X\) with coefficients in the field \(\Q(A)\) of
rational functions in the skein parameter \(A\). The lower bound of
Theorem~\ref{thm:main} yields infinitely many nonzero quantum evaluations
of the empty link, and these show that the skein module does not vanish.

\begin{corollary}\label{cor:skein}
Let \(X\) be a compact oriented three-manifold of zero simplicial
volume, with no restriction on its boundary. Then the skein module \(\KBS(X;\Q(A))\) is non-trivial. More
precisely, the class of the empty link is a nonzero element of
\(\KBS(X;\Q(A))\).
\end{corollary}

When the boundary of \(X\) is neither empty nor toroidal, the simplicial
volume in this statement is the relative simplicial volume of
\cite{Gromov}. We show in the proof that zero simplicial volume forces
every boundary component of \(X\) to be a torus or a sphere.

The second consequence concerns Dehn surgery. By \cite[Corollary~5.3]{DK}, restated as Theorem~\ref{thm:DK}(c) below, the
Turaev--Viro invariants do not increase under Dehn filling. The lower
bound of Theorem~\ref{thm:main} therefore passes from a Dehn filling of
zero simplicial volume to the manifold that is filled, whose own
simplicial volume need not vanish.

\begin{corollary}\label{cor:filling}
Let \(X\) be a compact oriented three-manifold with toroidal boundary,
and suppose that some partial or complete Dehn filling \(Y\) of \(X\) has
zero simplicial volume. Then there exist an even integer \(P>0\) and a
constant \(C>0\) such that, for all sufficiently large
\(r\equiv3\pmod P\), we have \(\TV_r(X)\ge r^{-C}\). In particular,
\(\LTV(X)\ge0\).
\end{corollary}

\subsection{Previous results}
The Turaev--Viro invariants were introduced in \cite{TV},
and the quantum invariants of three-manifolds in \cite{RT}.
The relation between the Turaev--Viro and Reshetikhin--Turaev
invariants was proved for closed manifolds in \cite{Roberts}.
For manifolds with boundary see \cite{BP} and the
\(\mathrm{SO}(3)\) version in \cite[Theorem~3.1]{DKY}.
The skein-theoretic construction of the
invariant and of the associated topological quantum field theory (TQFT) is
given in \cite{BHMV92,BHMV95}.

The volume conjecture for \(\LTV\) is formulated in
\cite[Conjecture~8.1]{DK}. The upper bound \(\LTV(X)\le C\|X\|\) is
\cite[Theorem~1.1]{DK}, and the behavior of \(\TV_r\) under connected sum
and Dehn filling that we use is \cite[Theorem~3.4(3) and
Corollary~5.3]{DK}. These statements are recalled in
Section~\ref{subsec:external}. We follow the notation of
\cite{DKM} for Seifert manifolds and for the
graph of a decomposition of a graph manifold. Earlier cases of the
conjecture are proved in \cite{DKM}: for Seifert manifolds that have
nonempty boundary or admit an orientation-reversing involution
\cite[Corollary~1.4]{DKM}, and for plumbed manifolds with nonempty
boundary whose graph satisfies a condition on its leaves
\cite[Corollary~5.4]{DKM}.

A \emph{graph manifold} is a closed three-manifold that is cut by a
family of disjoint embedded tori into Seifert fibered manifolds.
For graph manifolds whose Seifert pieces have orientable base, a
formula for the Reshetikhin--Turaev invariants associated with a
unimodal modular category is given in
\cite[Theorem~X.9.3.1]{Turaev}; see also
\cite[Section~7]{Hansen} for its application to Seifert manifolds.
For closed Seifert manifolds, a surgery-based formula for the
\(\mathrm{SU}(2)\) Reshetikhin--Turaev invariant at level \(r-2\) was
obtained in \cite[Theorem~8.4]{Hansen}. For a comparison of the
normalizations of the \(\mathrm{SU}(2)\)
invariant in the literature see \cite[Remark~4.2]{Liu}, and for the subsequent \(\mathrm{SU}(2)\)
asymptotic analysis see \cite{HansenAsym}. The matrices of the mapping class group action on
the state space of the torus are taken from
\cite[Section~5]{KMW}, and the meridian convention for Seifert pieces
from \cite[Section~2]{Liu}.
For asymptotic expansions of Witten--Reshetikhin--Turaev invariants
of negative definite plumbed three-manifolds, see also
\cite{Murakami}. In the present paper we need, in addition to an
asymptotic expansion, an exact representation valid at small levels
to exclude vanishing to all orders on the chosen progression.

For the application to skein modules we use the evaluation map of
\cite[Theorem~2]{GM}, in the form in which it is used in
\cite[Section~9, Theorem~9.1]{DKS}.

\subsection{Outline of the proof}\label{subsec:outline}
The main difficulty is cancellation. Knowing that a finite sum has an
asymptotic expansion and is nonzero at level three does not exclude decay
faster than every inverse power along the progression through three.
We show that cancellation to all orders would force the sum to vanish
at \emph{every} level of that progression.

By Section~\ref{subsec:external} it suffices to treat a closed irreducible
graph manifold \(Y\). Theorem~\ref{thm:glue} expresses \(\TV_r(Y)\) as
the squared modulus of a sum with one label per Seifert piece. At
\(r=3\) there is just one labeling and its contribution has modulus one.
Proposition~\ref{prop:splitting} lets us use orientable bases throughout.

For nonpositive orbifold Euler characteristics, the finite Fourier
transform of an inverse sine power converts the gluing formula into
polynomially weighted quadratic sums on fixed boxes
(Proposition~\ref{prop:grid}). A base of positive orbifold Euler characteristic reduces to
\(S^2\) with at most three exceptional fibers. The Euler number is then
nonzero, since zero Euler number would give \(S^2\times S^1\), contrary to
irreducibility. We perform the same Fourier inversion and sum the
original label first.
Completing the square leaves a one-dimensional grid sum and a finite
endpoint correction (Lemma~\ref{lem:positive}); in this case the
leading term has no logarithm.

Theorem~\ref{thm:dichotomy} handles cancellation in both kinds of sum;
its class of sums includes the endpoint corrections.
On each residue class, Proposition~\ref{vc5:exact} represents a normalized
sum exactly as a constant plus the Laplace transform of a holomorphic
function with a convergent expansion in \(\sqrt t\) and \(\log t\)
at zero. If all coefficients vanish, the identity theorem makes the
transform identically zero. Otherwise the first nonzero coefficient
gives the leading term. This proves nonvanishing on the class of three
(Lemma~\ref{lem:nonvanishing}) and gives the asserted asymptotics. Section~\ref{sec:main} completes
the proof and establishes the two applications.

\section{Preliminaries}\label{sec:prelim}

\subsection{TQFT preliminaries}\label{sec:tqft}
Let \(r\ge3\) be an odd integer. We set
\[
 A_r=\exp(\pi\ii/r),\qquad q_r=A_r^2=\exp(2\pi\ii/r).
\]
The Kauffman bracket skein parameter \(A_r\) has order \(2r\).
We write \(\RT_r\) for the \(\mathrm{SO}(3)\) TQFT at skein parameter
\(A_r\). In the notation of \cite[Theorem~2.3]{DKM}, its RT root is
\(A_r^4=\exp(4\pi\ii/r)\).

We write \(\TV_r(X)=\TV_r(X,q_r)\) for the \(\mathrm{SO}(3)\)
Turaev--Viro invariant \(\TV'_r(X)\) of \cite[Definition~2.8]{DKY} at the
skein parameter \(A_r\), that is, at \(q_r=A_r^2\). Its normalizing
constant \(\eta'_r\) equals the constant \(\eta_r\) of the normalization
below. Let \(b_0(X)\) be the number of closed components of \(X\), and
let \(b_2(X)\) be the second Betti number of \(X\) with coefficients in
\(\Z/2\). Comparing the state sum \cite[Section~3.1, equation~(5)]{DK}
with \cite[Definition~2.8]{DKY}, which use the same even colours and
differ only by a power of two, the state sum of \cite{DK} equals
\(2^{b_2(X)-b_0(X)}\TV_r(X)\); this is the factor by which the
invariant defined with all colours differs from the \(\mathrm{SO}(3)\) invariant in
\cite[Theorem~2.9]{DKY}. This factor depends only on \(X\), so it does
not affect \(\LTV(X)\). The results of \cite{DK} on connected sums and
on Dehn filling used below are statements about \(\RT_r\) or are proved
there through the identity \(\TV_r=\|\RT_r\|^2\) displayed below, so
they hold for \(\TV_r\). The upper bound of \cite[Theorem~1.1]{DK}
holds for \(\TV_r\) because the factor does not affect \(\LTV\).

For empty or toroidal boundary we have \(\chi(X)=0\). In this
normalization,
\[
 \TV_r(X)=\|\RT_r(X)\|^2,
 \qquad
 \TV_r(Y)=|\RT_r(Y)|^2 \quad (Y\text{ closed}).
\]
The first formula holds for \(X\) with toroidal boundary
\cite[Theorem~2.3]{DKM}; compare
\cite[Theorem~3.1, second formula, with Definition~2.8]{DKY} and
\cite[Theorem~3.7]{DK}, and see \cite[Remark~2.4]{DKM} for a misprint in
the root of unity in the latter. The second
formula is proved in \cite{Roberts}; see also \cite{BP}.
The first formula uses the Hermitian norm of the state \(\RT_r(X)\) on
the boundary of \(X\). On a disjoint union of tori this norm is the tensor
product of the positive definite torus norms.

The skein invariant is constructed
in \cite{BHMV92} and the TQFT in \cite[Theorem~1.4 and
Section~4]{BHMV95}. We use the gluing rules in the form of
\cite[Theorem~3.4]{DK}. To a closed oriented surface \(\Sigma\) the
theory assigns a complex vector space \(\RT_r(\Sigma)\), and
\[
 \RT_r(\Sigma\sqcup\Sigma')=
 \RT_r(\Sigma)\otimes\RT_r(\Sigma'),\qquad
 \RT_r(-\Sigma)=\overline{\RT_r(\Sigma)},\qquad
 \RT_r(\varnothing)=\C.
\]
Here \(\sqcup\) denotes the disjoint union, \(-\Sigma\) denotes
\(\Sigma\) with the opposite orientation, and \(\overline V\) denotes the
conjugate of a complex vector space \(V\). The first and third
identities are in \cite[Theorem~3.4(4)]{DK}; the second is part of the
axioms of \cite[Section~1]{BHMV95}.
A cobordism \(M\) from \(\Sigma\) to \(\Sigma'\) induces a linear
map \(\RT_r(M)\colon\RT_r(\Sigma)\to\RT_r(\Sigma')\). We fix lifts
when composing these maps. The resulting anomaly is a common
\emph{unit scalar}, that is, a complex number of modulus one, and it
disappears upon taking absolute values.

\emph{The core basis.}
Let \(D^2\) be the closed disk, and let \(T^2=\partial(D^2\times S^1)\)
be the standard torus.
As in \cite[Theorem~2.2]{DKM}, for \(1\le j\le r-1\) let
\(e_j\in\RT_r(T^2)\) be the state of the solid torus \(D^2\times S^1\)
with its core colored by the \((j-1)\)-st Jones--Wenzl idempotent. In
particular, \(e_1\) is the state of the empty solid torus. Write
\(r=2m+1\). The vectors \(e_1,\ldots,e_m\) form an orthonormal basis of
\(\RT_r(T^2)\), and \(e_j=e_{r-j}\) by \cite[Theorem~2.2]{DKM}.
For the basis with even idempotent labels see \cite[Corollary~4.10]{BHMV95}. Taking
the odd index from each pair \(\{j,r-j\}\) gives the same basis indexed
by the set
\[
 \J_r=\{1,3,\ldots,r-2\}.
\]

\emph{The Hermitian pairing.}
We use the convention of \cite[Section~5(c)]{KMW} for the Hermitian
pairing on \(\RT_r(T^2)\). For \(x=\sum_{j\in\J_r}x_j e_j\)
and \(y=\sum_{j\in\J_r}y_j e_j\) it is given by
\[
 \langle x,y\rangle_{T^2}=\sum_{j\in\J_r}\overline{x_j}\,y_j.
\]
This is the form of \cite{BHMV95} with its arguments interchanged
\cite[Section~5(c)]{KMW}. We take the pairing conjugate-linear in the
first variable, as in \cite{KMW}; \cite[Section~3.2]{DK} uses the
opposite convention, which does not affect norms.
Thus gluing along oppositely oriented copies of a torus \(\bT\)
contracts the two corresponding tensor factors by the linear map
\[
 \overline{\RT_r(\bT)}\otimes\RT_r(\bT)\longrightarrow\C,
 \qquad \overline{x}\otimes y\longmapsto\langle x,y\rangle_{\bT},
\]
where \(x,y\in\RT_r(\bT)\). The contraction acts by the identity
on the other tensor factors \cite[Theorem~3.4(6)]{DK}.

\emph{The torus matrices.}
We denote by \(\rho_r\) the representation of the extended mapping
class group of \(T^2\) on \(\RT_r(T^2)\) given by mapping
cylinders. We use the matrices of \cite[Section~5]{KMW},
\[
 S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad T=\begin{pmatrix}1&1\\0&1\end{pmatrix},
\]
and write \(\widetilde S=(S,0)\) and \(\widetilde T=(T,0)\) for
their lifts to the extended mapping class group. We let these matrices
act on column coordinates for an ordered meridian--longitude basis
\((\mer,\lon)\) of the first homology of \(T^2\), so that \(S\mer=\lon\)
and \(S\lon=-\mer\). Here \(\mer\) is the meridian of \(D^2\times S^1\),
which spans the Lagrangian fixed in \cite[Section~5]{KMW}. The basis
vectors of \cite[Section~5(c)]{KMW} are \((-1)^{m-1}\) times the core
basis vectors, which does not change the matrices.

Let \(\Sp\) be the matrix of
\(\rho_r(\widetilde S)\) in the core basis, and let \(\Tp\) be the matrix
of \(\rho_r(\widetilde T)\) with a common unit scalar removed. In the odd
indexing these matrices are
\[
 \Sp_{jk}=\frac{2}{\sqrt r}\sin\frac{2\pi jk}{r},
 \qquad \Tp_{jk}=\delta_{jk}q_r^{\bar 2 j^2},
 \qquad \bar 2=(r+1)/2,
\]
for \(j,k\in\J_r\), where \(\delta_{jk}\) is the Kronecker symbol.

To see this, recall that
\cite[Proposition~5.1, equations (15)--(16)]{KMW} gives a
signed sine matrix and the twists \((-A_r)^{j^2-1}\). Replacing the even
representatives by odd ones absorbs the sine signs. It does not change
the twists: since \(r\) is odd and \(A_r^r=-1\), we have
\((-A_r)^r=1\), hence for an even label \(i\) and its odd representative
\(r-i\)
\((-A_r)^{(r-i)^2-1}=(-A_r)^{i^2-1}(-A_r)^{r(r-2i)}=(-A_r)^{i^2-1}\).
Since \(r\) is odd, \(-A_r=q_r^{\bar 2}\). The twist is therefore
\(q_r^{\bar 2(j^2-1)}\), and removing the common scalar
\(q_r^{-\bar 2}\) gives the displayed twist.

\emph{The basis adapted to Seifert pieces.}
As in the proof of \cite[Theorem~5.2]{DK}, we denote an
orthonormal basis of \(\RT_r(T^2)\) by \((\varphi_j)_{j\in\J_r}\).
For the Seifert pieces we choose
\[
 \varphi_j=\rho_r(\widetilde S)^*e_j
          =\sum_{k\in\J_r}\Sp_{jk}e_k\in\RT_r(T^2).
\]
Here the star denotes the adjoint for the pairing
\(\langle\cdot,\cdot\rangle_{T^2}\). The second equality uses that
the matrix \(\Sp\) is real and symmetric, and the vectors \(\varphi_j\) are
orthonormal because \(\rho_r(\widetilde S)\) is unitary.
For a torus \(\bT\) with a fixed parametrization \(T^2\to\bT\),
we write \(\varphi_j^{\bT}\in\RT_r(\bT)\) for the image of \(\varphi_j\)
under the induced identification of state spaces.

\emph{Normalization.}
We set \(\eta_r=\Sp_{11}\). With this normalization,
\[
 \TV_r(S^3)=\eta_r^2,
 \qquad \TV_r(S^2\times S^1)=1.
\]
Both values follow from \(\RT_r(S^3)=\eta_r\) and
\(\RT_r(S^2\times S^1)=1\) \cite[Theorem~3.4(2)]{DK} and
\(\TV_r=|\RT_r|^2\) for closed manifolds.

\subsection{Turaev--Viro invariants and simplicial volume}
\label{subsec:external}

We restate, in the notation of this paper, the results on which the
reductions of Section~\ref{sec:main} rest. Recall the normalization
constant
\[
 \eta_r=\Sp_{11}=\frac{2}{\sqrt r}\sin\frac{2\pi}{r}.
\]

\begin{theorem}[{\cite[Theorem~1.1, Theorem~3.4(3) and Corollary~5.3]{DK}}]\label{thm:DK}
\leavevmode
\begin{enumerate}
\item[(a)] There is a universal constant \(C_{\mathrm{DK}}>0\) such that,
for every compact oriented three-manifold \(X\) with empty or toroidal
boundary, \(\LTV(X)\le C_{\mathrm{DK}}\|X\|\). In particular, if
\(\|X\|=0\) then \(\LTV(X)\le0\).
\item[(b)] Let \(r\ge3\) be odd. For closed oriented three-manifolds
\(Y\) and \(Z\),
\[
 \TV_r(Y\mathbin{\#}Z)=\eta_r^{-2}\TV_r(Y)\TV_r(Z).
\]
Moreover \(\TV_r\) is multiplicative under disjoint union.
\item[(c)] Let \(r\ge3\) be odd. Let \(X\) be a compact oriented
three-manifold with toroidal boundary, and let \(Y\) be obtained from
\(X\) by Dehn filling some or all of its boundary components. Then
\(\TV_r(X)\ge\TV_r(Y)\).
\end{enumerate}
\end{theorem}

Part~(b) is stated in \cite[Theorem~3.4(3)]{DK} for the invariant
\(\RT_r\), with the factor \(\eta_r^{-1}\); the form above follows from
\(\TV_r=|\RT_r|^2\) for closed manifolds, which is proved in
\cite{Roberts}; see also \cite{BP}.
Parts~(a) and~(c) hold for the normalization of \(\TV_r\) fixed in
Section~\ref{sec:tqft}: the factor relating it to the state sum of
\cite[Section~3.1]{DK} does not affect \(\LTV\), and
\cite[Corollary~5.3]{DK} is proved there through the identity
\(\TV_r=\|\RT_r\|^2\).

The next statement collects the properties of the simplicial volume that
we use. They are proved in \cite{Gromov} and
\cite{Thurston}. For the geometrization theorem we refer to
\cite{MorganTian}. The statements are recalled in the form used here in
\cite[Theorems~2.2 and~2.3]{DK}.

\begin{theorem}[{\cite{Gromov,Thurston}}]
\label{thm:gromov}
\leavevmode
\begin{enumerate}
\item[(a)] Let \(X\) be a closed oriented three-manifold with
\(\|X\|=0\). Then every prime summand of \(X\) has zero simplicial
volume, and the JSJ decomposition of a prime summand has no hyperbolic
piece. This is immediate from the definition of the simplicial volume
in the introduction. That this definition gives a constant multiple of
the Gromov norm follows
from the additivity of the Gromov norm under
connected sum, its additivity along incompressible tori, and its
proportionality to the hyperbolic volume \cite{Gromov,Thurston}, for
which see \cite[Theorem~2.2(1), (3), (5)]{DK}, together with the
geometrization theorem \cite{MorganTian}, for which see
\cite[Theorem~2.3]{DK}.
\item[(b)] Let \(X\) be a compact oriented three-manifold with toroidal
boundary and \(\|X\|=0\). Then every manifold obtained from \(X\) by Dehn
filling has zero simplicial volume, because the Gromov norm does not
increase under Dehn filling \cite{Gromov,Thurston}; see
\cite[Theorem~2.2(4)]{DK}.
\end{enumerate}
\end{theorem}

\section{A gluing formula for graph manifolds}\label{sec:glue}

We derive the graph-manifold gluing formula in the conventions of
Section~\ref{sec:tqft}. Compare \cite[Theorem~X.9.3.1]{Turaev}, which
concerns unimodal modular categories and Seifert pieces with orientable
base, and \cite[Section~7]{Hansen}.

\emph{The graph of a decomposition.}
Let \(Y\) be a closed graph manifold, cut along a family of disjoint
embedded tori into Seifert fibered pieces. Analogously to
\cite[Section~4.4]{DKM}, we denote the graph of the chosen
decomposition by \(T(Y)\) and its vertex and edge sets by
\(\mathcal V\) and \(\mathcal E\), respectively.
A vertex \(v\) corresponds to a Seifert piece \(S_v\). An edge
\(e\) corresponds to a torus \(T_e\) along which we cut \(Y\).
The two copies of \(T_e\) belong to the pieces at the endpoints of
\(e\). For a loop they are distinct boundary components of the same
piece.

\emph{The pieces.}
Write \(S_v=S(B_v;q_1/p_1,\ldots,q_{n_v}/p_{n_v})\), in the notation of
\cite[Section~3]{DKM} for the Seifert manifold with base orbifold \(B_v\)
and fillings of slopes \(q_i/p_i\). We assume that the base orbifold \(B_v\) is
orientable, of genus \(g_v\) with \(d_v\) boundary circles. Thus
\(d_v\) is the valence of \(v\), counting a loop twice. We put
\[
 P_v=\Sigma_{g_v,d_v+n_v}\times S^1 ,
\]
where \(\Sigma_{g,b}\) denotes the compact orientable surface of genus
\(g\) with \(b\) boundary circles.
The piece \(S_v\) is obtained by filling \(n_v\) boundary tori of
\(P_v\). The other \(d_v\) boundary tori are used in the graph gluings.

Regard every boundary torus \(\bT\) of \(P_v\) as incoming,
with orientation opposite to its boundary orientation. We parametrize
\(\bT\) by the meridian--fiber basis
\[
 \mer=[\partial D^2],\qquad \lon=[S^1],
\]
where \(D^2\) is the disk removed from the base surface at \(\bT\) and
\(\partial D^2\) is oriented as its boundary
\cite[Section~2, the paragraph following equation (2.1)]{Liu}. Thus \(P_v\) is a
cobordism to the empty surface, and it gives a linear functional
\[
 \RT_r(P_v)\colon
 \bigotimes_{\bT\subset\partial P_v}\RT_r(\bT)\longrightarrow\C.
\]
The tensor product has one factor for each incoming torus.

\emph{The fillings.}
Denote the tori to be filled at \(v\) by \(\bT_1,\ldots,\bT_{n_v}\),
suppressing \(v\) in the filling data, and let \((\mer_i,\lon_i)\) be the
meridian--fiber basis of \(\bT_i\). The filling slope on \(\bT_i\) is
\[
 \mathbf s_i=p_i\mer_i+q_i\lon_i,\qquad p_i>0,\quad\gcd(p_i,q_i)=1.
\]
A filling with \(p_i=1\) gives an ordinary fiber. The number
\(n_v\) counts all fillings, including ordinary-fiber fillings.

For a closed orientable-base Seifert piece we include an ordinary-fiber
filling if necessary to encode the integer part of the Seifert Euler
number. Thus the case with no boundary components and no fillings in
the definition of \(P_v\) is the product bundle. The orbifold Euler
characteristic of the base is
\[
 \chi_v=\chi_{\mathrm{orb}}(B_v)
       =2-2g_v-d_v-\sum_{i=1}^{n_v}\left(1-\frac1{p_i}\right).
\]

For the filling along \(\mathbf s_i\), the solid torus determines
a vector \(e_r(\mathbf s_i)\in\RT_r(\bT_i)\), as in
\cite[proof of Proposition~6.1, equation~(6)]{DKM}. The matrix
conventions are not fixed in \cite{DKM}; we use those of
Section~\ref{sec:tqft}. In the chosen
parametrization this vector is
\(\rho_r(\widetilde\phi_{\mathbf s_i})e_1\). Here
\(\phi_{\mathbf s_i}\) is a mapping class that sends the meridian to
\(\mathbf s_i\), so that its matrix has first column
\((p_i,q_i)^{\mathsf t}\), where \({}^{\mathsf t}\) denotes the transpose,
and the tilde denotes a choice of lift. We
define the coefficients \(K_i(j)\), for \(j\in\J_r\), by the expansion
\[
 e_r(\mathbf s_i)=\sum_{j\in\J_r}K_i(j)\varphi_j^{\bT_i}
\]
in the factor \(\RT_r(\bT_i)\).

By orthonormality and the definition of \(\varphi_j\),
\[
 K_i(j)=\langle\varphi_j^{\bT_i},e_r(\mathbf s_i)\rangle_{\bT_i}
       =\langle e_j,\rho_r(\widetilde S)
                     \rho_r(\widetilde\phi_{\mathbf s_i})e_1\rangle_{T^2}
       =\bigl[\rho_r(\widetilde S\widetilde\phi_{\mathbf s_i})\bigr]_{j1}.
\]

\emph{The edges.}
For an edge \(e=vw\), write \(T_e^+\) and \(T_e^-\) for the
incoming tori at \(v\) and \(w\), respectively. We write the gluing
homeomorphism \(T_e^-\to T_e^+\) as \(g_e\circ\iota\). Here \(\iota\) is
the reflection with matrix \(\operatorname{diag}(-1,1)\) in the chosen
marking, and \(g_e\) preserves orientation. The reflection extends over the solid
torus as \((z,t)\mapsto(\bar z,t)\), which maps the core to itself.
Since \(\RT_r(-\Sigma)=\overline{\RT_r(\Sigma)}\), the extension induces
an antilinear map of \(\RT_r(T^2)\), which sends the state of a solid
torus with colored core to the state of its mirror image. The mirror
image of a Jones--Wenzl idempotent is the Jones--Wenzl idempotent.
The reflection fixes the core and its framing, given by the push-off at
\(z=1\), so a colored core is mapped to itself. Hence this map fixes
every \(e_j\), with the same scalar, namely \(1\), for all \(j\), and
acts by conjugating the coefficients in the core basis. Compare the proof of
\cite[Proposition~5.2]{KMW}, where the reflection is treated by passing to
mirror images, and \cite[Section~6.1]{KMW}.
In particular, it identifies \(\overline{\varphi_k^{T_e^-}}\)
with \(\varphi_k^{T_e^-}\), since the coefficients \(\Sp_{k\ell}\)
are real.

We put
\[
 A_e=\rho_r(\widetilde g_e)\colon
       \RT_r(T_e^-)\longrightarrow\RT_r(T_e^+),\qquad
 U_e(j,k)=
 \big\langle\varphi_j^{T_e^+},A_e\varphi_k^{T_e^-}\big\rangle_{T_e^+}
\]
for \(j,k\in\J_r\). Both entries of this pairing belong to
\(\RT_r(T_e^+)\).

The cylinder on \(T_e^-\), with both ends outgoing, has
tensor
\[
 \sum_{k\in\J_r}\overline{\varphi_k^{T_e^-}}\otimes\varphi_k^{T_e^-}.
\]
Applying \(g_e\circ\iota\) to the first end gives the gluing tensor
\[
 \sum_{k\in\J_r} A_e\varphi_k^{T_e^-}\otimes\varphi_k^{T_e^-}
  =\sum_{j,k\in\J_r}U_e(j,k)\,
    \varphi_j^{T_e^+}\otimes\varphi_k^{T_e^-}.
\]

\emph{The gluing formula.}
With these data the invariant is a sum over labelings of the vertices.

\begin{theorem}\label{thm:glue}
Let \(Y\) be a closed graph manifold with a decomposition into Seifert
pieces \(S_v\), \(v\in\mathcal V\), with orientable base orbifolds, and
let \(K_i\) and \(U_e\) be the filling coefficients and edge matrices
defined above. For each assignment of indices to the vertices of
\(T(Y)\), write \(j_v\in\J_r\) for the index at \(v\). Then
\[
 \TV_r(Y)=\left|
 \sum_{(j_v)\in\J_r^{\mathcal V}}
 \prod_{v\in\mathcal V}
 \left(\Sp_{1j_v}^{2-2g_v-d_v-n_v}\prod_{i\text{ at }v}K_i(j_v)\right)
 \prod_{e=vw}U_e(j_v,j_w)
 \right|^2.
\]
In particular, for \(Y=S(B;q_1/p_1,\ldots,q_n/p_n)\) with
closed orientable base orbifold \(B\) of genus \(g\),
\[
 \TV_r(Y)=
 \left|\sum_{j\in\J_r}\Sp_{1j}^{2-2g-n}
                  \prod_{i=1}^n K_i(j)\right|^2 .
\]
\end{theorem}

\begin{proof}
We first show that the basis \((\varphi_j)\) diagonalizes the operations
induced by the product of a pair of pants with a circle. We then evaluate
the functional \(\RT_r(P_v)\) on basis vectors and contract.

\emph{The pair-of-pants product.}
Regard the pair of pants \(\Sigma_{0,3}\) as having two incoming boundary
circles and one outgoing boundary circle. The cobordism
\(\Sigma_{0,3}\times S^1\) induces a product
\[
 \mathsf{m}\colon\RT_r(T^2)\otimes\RT_r(T^2)\longrightarrow\RT_r(T^2).
\]

In \(\Sigma_{0,3}\times S^1\) the cores of the solid tori glued to the
incoming boundary are parallel to the circle factor, so \(\mathsf{m}\)
places colored fiber-cores side by side. The map \(\rho_r(\widetilde S)\)
exchanges the meridian with the longitude. It therefore turns a core
parallel to the fiber into a circle encircling the core of the
complementary solid torus.

Fix \(j\) and define the linear functional
\(\ev_j\) on \(\RT_r(T^2)\) by
\[
 \ev_j(x)=\langle e_j,\rho_r(\widetilde S)x\rangle_{T^2}/\Sp_{j1}.
\]
Thus \(\ev_j(x)\) is the effect of encircling the core colored \(j-1\)
by the state \(x\), divided by the evaluation of that core alone.
By definition,
\[
 \ev_j(e_k)=\Sp_{jk}/\Sp_{j1},
\]
the ratio of the Hopf link evaluation to the evaluation of the core
alone. Cutting the colored core gives the simple object \(f_{j-1}\).
An encircling state acts on it by a scalar, which closing the core
identifies with the above ratio since \(\Sp_{j1}\ne0\).
Two parallel encirclings compose, so \(\ev_j\) is a character of
\(\mathsf{m}\).

The characters \(\ev_j\), \(j\in\J_r\),
separate states because \(\Sp\) is invertible. Sine orthogonality gives
\(\ev_j(\varphi_\ell)=\delta_{j\ell}/\Sp_{j1}\). Consequently
\[
 \mathsf{m}(\varphi_j\otimes\varphi_k)
   =\delta_{jk}\Sp_{1j}^{-1}\varphi_j,\qquad
 \mathsf{m}^*(\varphi_j)=\Sp_{1j}^{-1}\varphi_j\otimes\varphi_j .
\]

By the axioms of \cite[Section~1]{BHMV95}, namely axiom~(Q2) and
involutivity, we have \(\RT_r(-\Sigma)=\overline{\RT_r(\Sigma)}\), and
gluing is computed by a non-degenerate Hermitian form. Hence a
cobordism with reversed orientation, read backwards, induces the adjoint
map, up to the anomaly unit. On the torus this form is positive definite
\cite[Remark~4.12]{BHMV95}. For odd \(r\), \cite[Theorem~1.4]{BHMV95}
gives a TQFT on the category of cobordisms with even links, which
contains the cobordisms used here. Hence the reversed cobordism induces
the adjoint \(\mathsf{m}^*\) for the Hermitian gluing pairing. The cap sends \(\varphi_j\) to
\(\langle e_1,\varphi_j\rangle_{T^2}=\Sp_{1j}\). A handle
acts by \(\mathsf{m}\mathsf{m}^*\), with eigenvalue \(\Sp_{1j}^{-2}\) on
\(\varphi_j\).

\emph{The functional of a piece.}
Put \(b=d_v+n_v\) and suppose first that \(b\ge1\). Decompose \(P_v\)
into \(b-1\) products, \(g_v\) handles and one cap. The tori along which
we cut, including the outgoing tori of the products, are parametrized by
a boundary circle of the base and the fiber; two such parametrizations
differ by \(\pm I\), possibly composed with a reflection of the type of
\(\iota\). Up to a unit scalar, \(-I=S^2\) acts by \(\Sp^2=I\), since
\(\Sp\) is real, symmetric and unitary, and such a reflection fixes each \(\varphi_j\) because
\(\Sp\) is real, as shown for \(\iota\) above. Hence these choices do not
affect the computation. For each incoming
torus \(\bT\) choose \(j_{\bT}\in\J_r\). With compatible lifts we have
\[
 \RT_r(P_v)\left(\bigotimes_{\bT\subset\partial P_v}
                    \varphi_{j_{\bT}}^{\bT}\right)
 =
 \begin{cases}
  \Sp_{1j}^{2-2g_v-d_v-n_v}, & j_{\bT}=j\text{ for every }\bT,\\
  0, & \text{otherwise}.
 \end{cases}
\]
The products force all the labels to agree, and the
exponent is \(-(b-1)-2g_v+1=2-2g_v-d_v-n_v\). We denote the common
index by \(j_v\in\J_r\).

Suppose now that \(b=0\). Remove and refill a neighborhood of
an ordinary fiber with fraction \(0/1\). Its coefficient
\(\langle\varphi_j,e_1\rangle_{T^2}=\Sp_{1j}\) compensates for
the additional boundary component. In this case there are no labels on
\(P_v\), and \(\RT_r(P_v)\) is the scalar
\(\sum_{j\in\J_r}\Sp_{1j}^{2-2g_v}\), in agreement with the formula of
the theorem.

\emph{Contraction.}
All scalar factors due to choices of lifts and the reflection convention
are common unit scalars, independent of the labels of the tensor factors.
Only the positive definite Hermitian forms on the torus factors are used
in this calculation; no positivity assertion for higher-genus state
spaces is needed.

Substituting the filling vectors and the gluing tensors into
these functionals gives \(K_i(j_v)\) for the \(i\)-th filling
at \(v\) and \(U_e(j_v,j_w)\) for \(e=vw\). A loop contributes
\(U_e(j_v,j_v)\). Summing over the assignments \(v\mapsto j_v\)
gives \(\RT_r(Y)\) up to a common unit scalar. The formula for
\(\TV_r(Y)\) follows from \(\TV_r(Y)=|\RT_r(Y)|^2\). The one-vertex case
is the special case of a graph with a single vertex and no edges.
\end{proof}

\section{A refinement of the JSJ family with orientable base orbifolds}
\label{sec:splitting}

Theorem~\ref{thm:glue} requires Seifert pieces with orientable base
orbifolds, and the reduction of Section~\ref{sec:grid} requires in
addition that these orbifolds have nonpositive orbifold Euler
characteristic. In this section we show that an irreducible graph manifold
admits a decomposition with these properties, with one family of
exceptions that is treated separately in Section~\ref{sec:main}.

Throughout the section, \(Y\) is a closed irreducible graph manifold.
Our convention includes torus bundles and torus semi-bundles admitting
such a torus decomposition, including the Sol cases (a torus bundle
can be cut along a fiber into \(T^2\times[0,1]\)).
Let \(\mathcal T_{\rm JSJ}\) be the minimal family of disjoint
incompressible tori splitting \(Y\) into Seifert fibered manifolds.
A family with Seifert pieces that is minimal among such families is
minimal among families whose pieces are atoroidal or Seifert fibered.
Indeed, suppose that a proper subfamily of such a family \(\mathcal F\)
has atoroidal or Seifert fibered pieces. By minimality of \(\mathcal F\)
one of these pieces, say \(P\), is not Seifert fibered, so it is
atoroidal and contains a torus \(T\in\mathcal F\) that is not in the
subfamily. Since \(T\) is incompressible in \(Y\), it is incompressible
in \(P\), hence parallel to a component of \(\partial P\). The piece of
\(Y\) cut along \(\mathcal F\) adjacent to \(T\) on that side is
therefore a product \(T^2\times[0,1]\), and removing \(T\) from
\(\mathcal F\) leaves Seifert fibered pieces, contrary to minimality.
So the family is unique up to isotopy \cite[Theorem~1.9]{Hatcher}; it
may be empty. A torus in a Seifert fibered manifold is \emph{vertical} if it
is a union of fibers.

\begin{proposition}\label{prop:splitting}
Let \(Y\) be a closed irreducible graph manifold. After a choice of
Seifert fibrations of the pieces of \(Y\) cut along
\(\mathcal T_{\rm JSJ}\), after adding at most one vertical torus per
piece, and after choosing on each piece cut off by an added torus a
Seifert fibration that may differ from the restriction of the original
one, the manifold \(Y\) has one of the following presentations.
\begin{enumerate}
\item[(i)] The manifold \(Y\) is cut along a family of disjoint
embedded tori into Seifert pieces \(S_v\), and each \(S_v\) has an
orientable base orbifold \(B_v\) with \(\chi_v\le0\).
\item[(ii)] There are no cutting tori, and \(Y\) fibers over
\(S^2\) with positive orbifold Euler characteristic.
\end{enumerate}
\end{proposition}

\begin{proof}
We treat one piece at a time. We first show that a base orbifold of
positive orbifold Euler characteristic occurs only when the piece is all
of \(Y\), and that this leads to~(ii). We then modify the pieces with
non-orientable base, according to the parity of the non-orientable genus.

\emph{Pieces with boundary.}
Choose a Seifert fibration \(\pi\colon M\to B\) of a piece \(M\) of \(Y\)
cut along \(\mathcal T_{\rm JSJ}\). If \(\partial M\ne\varnothing\), then
\(\chi_{\mathrm{orb}}(B)\le0\). Indeed, the only base with boundary and
positive orbifold Euler characteristic is a disk with at most one cone
point. In that case \(M\) is a solid torus, and a meridian disk compresses
a torus of \(\mathcal T_{\rm JSJ}\), which is impossible.

\emph{Positive orbifold Euler characteristic.}
Suppose that \(\chi_{\mathrm{orb}}(B)>0\). By the previous step \(M=Y\),
and the underlying surface of \(B\) is \(S^2\) or the real projective
plane \(\mathbb{RP}^2\). In
the latter case there is at most one cone point. In the notation of \cite{Hatcher},
\(Y=M(-1,0;q/p)\), where \(p=1\) is allowed. The case \(q=0\) gives
\(\mathbb{RP}^3\#\mathbb{RP}^3\) \cite[pp.~30--31]{Hatcher}, where
\(\mathbb{RP}^3\) is the real projective space; this is contrary to
irreducibility.

For \(q\ne0\) the same manifold fibers over \(S^2\) with
multiplicities \(2,2,|q|\), where multiplicity one denotes an
ordinary fiber \cite[Theorem~2.3(d)]{Hatcher}.
The new base has orbifold Euler characteristic \(1/|q|\).
In both cases we obtain~(ii).

\emph{Nonpositive orbifold Euler characteristic.}
Assume now that \(\chi_{\mathrm{orb}}(B)\le0\). We leave \(M\) unchanged
if \(B\) is orientable. Otherwise the underlying surface of \(B\) is
the compact non-orientable surface \(\Nn_{h,d}\) of some non-orientable
genus \(h\ge1\) with some number \(d\) of boundary circles; this surface is denoted by \(P_{h,d}\) in \cite[Section~3]{DKM}. We choose a simple closed curve \(\gamma\)
in the base, away from the cone points, whose complement is orientable.
As in the proof of \cite[Theorem~3.1]{DKM}, where the base is cut along
curves whose preimages are vertical tori, we then cut along
the inverse image of a two-sided curve in the base. The choice depends on
the parity of \(h\).

\emph{Even genus \(h=2g+2\).}
The surface \(\Nn_{h,d}\) is obtained from \(\Sigma_{g,d+2}\) by
identifying two boundary circles by a map preserving the induced boundary
orientations. Their common image \(\gamma\) is two-sided.
Since \(M\) is orientable, \(\pi^{-1}(\gamma)\) is an orientable
circle bundle over a circle, hence a torus. Cutting along it
leaves a single piece over \(\Sigma_{g,d+2}\) with all the
original cone points. Gluing the two new boundary tori to
each other adds a loop to \(T(Y)\). For instance, cutting
the twice-punctured Klein bottle \(\Nn_{2,2}\) gives
\(\Sigma_{0,4}\). The orientable circle bundle over \(\Nn_{2,2}\) is
treated differently in \cite[proof of Lemma~3.3(b)]{DKM}, where it is
shown to be a genus-one mutant of \(S^1\times\Sigma_{1,2}\).

\emph{Odd genus \(h=2g+1\).}
By \cite[Lemma~6.1]{DK} there is a one-sided simple closed curve
\(\gamma\) in \(\Nn_{h,d}\) with orientable complement, and we may take
it disjoint from the cone points. A regular neighborhood \(\Mb\) of
\(\gamma\) disjoint from the cone points is a M\"obius band, and
\(\Nn_{h,d}\) is \(\Sigma_{g,d+1}\) with \(\Mb\) attached along one
boundary circle. The preimage \(\pi^{-1}(\gamma)\) is a Klein bottle. As in Case~2 of the
proof of \cite[Theorem~6.2]{DK}, the preimage \(W=\pi^{-1}(\Mb)\)
is the orientable twisted interval bundle over this Klein bottle.
Cutting along the torus \(\partial W=\pi^{-1}(\partial\Mb)\)
separates \(W\) from the piece over \(\Sigma_{g,d+1}\), which contains
all the original cone points.

We give \(W\) its other Seifert
fibration, over a disk with two cone points of order two
\cite[Theorem~2.3(b)]{Hatcher}. Thus \(W\) gives a new vertex
of valence one with \(\chi_v=1-2(1-1/2)=0\). If \(B\) is a
M\"obius band without cone points, we change the
fibration on \(M=W\) without cutting. No torus is added in this case:
the new fibration of the piece \(M\) is the choice of Seifert fibration
allowed by the first clause of the proposition.

\emph{Conclusion.}
In both parities the surface carrying the original cone points has
Euler characteristic \(2-h-d\). Thus its orbifold Euler characteristic
is unchanged, and it is nonpositive.

This gives~(i).
\end{proof}

Henceforth \(T(Y)\) denotes the graph of this refined splitting,
defined analogously to \cite[Section~4.4]{DKM}. For an edge coming from a JSJ torus the
gluing map is the original one. For an edge coming from an added torus it
is the identification of the two sides of the cut. In both cases we write
it as \(g_e\circ\iota\) as in Section~\ref{sec:glue}, with \(g_e\) expressed
in the meridian--fiber bases of the two adjacent pieces. On the boundary
of a piece \(W\) of the odd case we use the basis of its new fibration.
In case~(i) of
Proposition~\ref{prop:splitting}, the condition \(\chi_v\le0\) is
equivalent to
\begin{equation}\label{eq:orb-bound}
 \sum_{i=1}^{n_v}\frac1{p_i}\le 2g_v-2+d_v+n_v
 \qquad\text{for every }v\in\mathcal V.
\end{equation}

\section{Reduction of the gluing sum to quadratic exponential sums on
grids}\label{sec:grid}

\subsection{Grids and admissible levels}
Suppose \(Y\) has the presentation in case~(i) of
Proposition~\ref{prop:splitting}. Write \(\mathcal C_r(Y)\) for the
sum inside the absolute value in Theorem~\ref{thm:glue}, so
\(\TV_r(Y)=|\mathcal C_r(Y)|^2\). We will express this sum on
fixed boxes with polynomial weights and quadratic phases.

A \emph{box} \(\Bx\subset\R^d\) is a product of bounded intervals
of positive length with integer endpoints, each endpoint included or
omitted independently. Its grid is
\(\mathcal G_r(\Bx)=\Bx\cap r^{-1}\Z^d\).

\emph{Admissible levels.}
Let
\[
 D=6\operatorname{lcm}_i p_i ,
\]
where the least common multiple is taken over all the fillings of all
the pieces, and is equal to one if there are no fillings. We work at the
levels
\[
 r=3s,\qquad s\equiv1\pmod D.
\]
These are the positive integers \(r\equiv3\pmod{3D}\). They include
\(r=3\), and for each of them \(s\) is coprime to \(6p_i\) for every
\(i\).

\emph{Edge words.}
For each edge \(e=vw\) choose a word in \(S,T\) representing
\(Sg_eS^{-1}\). Since \(\Sp\) is real, symmetric and unitary, we have
\(\Sp^{-1}=\Sp\). Thus in the \(\varphi\)-basis the edge
matrix has the form
\begin{equation}\label{eq:edgeword}
 (U_e(j,k))_{j,k\in\J_r}=\Sp A_e\Sp^*
 =\xi_{e,r}\Tp^{a_{e,0}}\prod_{\ell=1}^{n_e}
            \bigl(\Sp\Tp^{a_{e,\ell}}\bigr).
\end{equation}
Here \(A_e\) is written in the core basis, the star denotes the
conjugate transpose of a matrix, \(\xi_{e,r}\) is a unit
scalar, the exponents \(a_{e,\ell}\) are integers,
and \(n_e\) is the number of occurrences of \(\Sp\). If necessary we
insert \(\Sp^2=\Id\), so that \(n_e\ge1\). We fix these words for
all levels, and we put
\[
 n_{\mathcal E}=\sum_{e\in\mathcal E}n_e,\qquad
 \mathcal V_+=\{v\in\mathcal V\mid 2g_v-2+d_v+n_v>0\}.
\]

\begin{proposition}\label{prop:grid}
Let \(Y\) be a closed graph manifold presented as in case~(i) of
Proposition~\ref{prop:splitting}, so that \(\chi_v\le0\) at every vertex,
and fix the edge words as above. Then there exist a constant \(c_0>0\), a
finite set \(I\), and, for each \(\alpha\in I\), a number
\(c_\alpha\in\C\), an integer \(m_\alpha\), a box \(\Bx_\alpha\), a
polynomial \(p_\alpha\) with complex coefficients, and a polynomial
\(Q_\alpha\) of degree at most two with rational coefficients, all
independent of \(r\), with the following property. For every positive
integer \(r\equiv3\pmod{3D}\), including \(r=3\),
\begin{equation}\label{eq:gridresult}
 \mathcal C_r(Y)=\xi_r c_0 r^\vartheta Z_r,\qquad
 \vartheta=\tfrac12\left(\sum_{v\in\mathcal V}(2g_v-2+d_v)
            -n_{\mathcal E}\right)-|\mathcal V_+|,
\end{equation}
where \(\xi_r\) is a unit scalar and
\begin{equation}\label{eq:Zgrid}
 Z_r=\sum_{\alpha\in I} c_\alpha r^{m_\alpha}
     \sum_{x\in\mathcal G_r(\Bx_\alpha)}
           p_\alpha(x)\exp(2\pi\ii rQ_\alpha(x)).
\end{equation}
Each box \(\Bx_\alpha\) has integer endpoints, and the dimension of its
grid is
\[
 d=|\mathcal V|+\sum_{e\in\mathcal E}(n_e-1)+|\mathcal V_+|.
\]
In particular, \(|\RT_r(Y)|=c_0 r^\vartheta |Z_r|\).
\end{proposition}

The proof occupies the rest of the section. We first compute the Fourier
coefficients needed for the inverse powers of sines in
Theorem~\ref{thm:glue} (Lemmas~\ref{lem:poly} and~\ref{lem:vertex}). We then compute the
filling coefficients (Lemma~\ref{lem:fill}), and prove
Proposition~\ref{prop:grid}.

\subsection{Fourier inversion at a vertex}
Write \(e(u)=\exp(2\pi\ii u)\). For \(N\ge1\) define \(f_N(1)=0\)
and \(f_N(z)=(1-z)^{-N}\) at the other \(r\)-th roots of unity. Put
\[
 F_N(k,r)=\sum_{z^r=1}f_N(z)z^k .
\]
By orthogonality of characters,
\begin{equation}\label{eq:finv}
 f_N(z)=\frac1r\sum_{k=k_0}^{k_0+r-1} F_N(k,r)z^{-k}
 \qquad (z^r=1,\ k_0\in\Z).
\end{equation}
In particular \(F_N\) is periodic in \(k\) and has mean zero.

\begin{lemma}\label{lem:poly}
There is a polynomial \(P_N(X,R)\in\Q[X,R]\) such that, for every
integer \(r\ge1\),
\(F_N(k,r)=P_N(k,r)\) for \(1\le k\le r+N-1\).
In particular \(P_1(X,R)=X-(R+1)/2\).
\end{lemma}
\begin{proof}
For \(1\le k<r\) we have
\(F_1(k+1,r)-F_1(k,r)=-\sum_{z^r=1,\,z\ne1}z^k=1\).
The mean fixes the constant. For \(N>1\), subtraction gives
\[
 F_N(k+1,r)-F_N(k,r)=-F_{N-1}(k,r).
\]
Write \(P_{N-1}(X,R)=\sum_m b_m(R)\binom{X-1}{m}\). Then
\[
 P_N(X,R)=\sum_m b_m(R)\left(
 \frac{1}{m+2}\binom{R-1}{m+1}-\binom{X-1}{m+1}\right)
\]
has the required difference for \(1\le k\le r+N-2\) by Pascal's
identity. Its mean on \(1,\ldots,r\) vanishes since
\(\sum_{k=1}^r\binom{k-1}{m+1}=\binom r{m+2}\).
This proves equality on the full stated interval.
\end{proof}

At a vertex the inverse sine power is multiplied by a linear phase
from the filling coefficients. Choosing the starting index in
\eqref{eq:finv} absorbs that phase into a shift of the Fourier index.

\begin{lemma}\label{lem:vertex}
Let \(r\ge3\) be odd, let \(N\ge1\) be an integer, let \(\lambda\in\Q\)
with \(|\lambda|\le N\), and let \(1\le j\le r-1\). Put
\(t=(N+\lambda)/2\) and \(k_0=\max(1,\lceil t\rceil)\), where
\(\lceil t\rceil\) is the least integer not smaller than \(t\). Then
\begin{equation}\label{eq:invvertex}
 \Sp_{1j}^{-N}\exp(2\pi\ii\lambda j/r)
 =\frac{(-\ii\sqrt r)^N}{r}
   \sum_{k=k_0}^{k_0+r-1} P_N(k,r)
         \exp\left(-\frac{4\pi\ii j(k-t)}{r}\right).
\end{equation}
Here \(\Sp_{1j}\) is defined by the sine formula
\(\Sp_{1j}=(2/\sqrt r)\sin(2\pi j/r)\) on the whole
range \(1\le j\le r-1\).
\end{lemma}
\begin{proof}
As \(r\) is odd, \(q_r^{2j}\ne1\) on this range. From
\[
 \Sp_{1j}=\frac{q_r^j-q_r^{-j}}{\ii\sqrt r}
 \quad\text{we get}\quad
 \Sp_{1j}^{-N}=(-\ii\sqrt r)^N q_r^{Nj} f_N(q_r^{2j}).
\]
Apply \eqref{eq:finv} at \(z=q_r^{2j}\) and multiply by
\((-\ii\sqrt r)^N\exp(2\pi\ii(N+\lambda)j/r)\).
The exponential in the \(k\)-th term is
\[
 \exp\left(\frac{2\pi\ii j}{r}(N+\lambda-2k)\right)
 =\exp\left(-\frac{4\pi\ii j(k-t)}{r}\right).
\]
Since \(0\le t\le N\), we have \(1\le k_0\le N\). Thus
\(k_0+r-1\le r+N-1\), and Lemma~\ref{lem:poly} replaces
every \(F_N(k,r)\) by the value \(P_N(k,r)\) of the same polynomial.
This is \eqref{eq:invvertex}.
\end{proof}

\emph{Rescaling the Fourier index.}
The choice of the first index \(k_0\) puts the shifted index
on a fixed interval after rescaling. Choose a positive integer
\(\tau\) with \(\tau t\in\Z\), and set
\[
 u=\tau(k-t),\qquad x=j/r,\qquad y=u/r.
\]
If \(t>0\), then \(k\) runs over the integers in \([t,t+r)\).
If \(t=0\), it runs from \(1\) to \(r\). Thus \(u\) runs over
the integers satisfying
\begin{equation}\label{eq:shiftgrid}
 u\equiv-\tau t\pmod{\tau},\qquad
 y\in\begin{cases}[0,\tau),&t>0,\\(0,\tau],&t=0,\end{cases}
\end{equation}
and over no others.

Each summand in \eqref{eq:invvertex} becomes
\[
 P_N(t+ry/\tau,r)\,
       \exp\left(2\pi\ii r\left(-\frac{2}{\tau}xy\right)\right).
\]
This is a polynomial in \(r\) and \(y\) times an exponential with a
bilinear phase. There is a single new coordinate \(y\) for the
entire inverse power. When \(N=0\) and \(|\lambda|\le N\),
the two factors on the left of \eqref{eq:invvertex} have
product one and no new index is needed.

\subsection{The coefficients of the filling vectors}

For a filling of slope
\(\mathbf s_i=p_i\mer_i+q_i\lon_i\), recall that \(K_i(j)\)
is the coefficient of \(\varphi_j^{\bT_i}\) in the vector
\(e_r(\mathbf s_i)\). We compute its dependence on \(j\) and \(r\) at the
admissible levels. For \(\sigma=\pm1\) and \(j\in\Z\) put
\[
 L_{i,\sigma}(j)=-\frac{q_i}{2p_i}j^2-\frac{\sigma}{p_i}j.
\]

\begin{lemma}\label{lem:fill}
For a fixed filling of slope \(\mathbf s_i\) there are functions
\(c_{i,\sigma}\colon\Z\to\C\), \(\sigma=\pm1\), of period \(D\) and
independent of \(r\), with the following property. For every \(r=3s\)
with \(s\equiv1\pmod D\) there is a unit scalar \(\omega_i(r)\),
independent of \(j\) and \(\sigma\), such that for every \(j\in\J_r\)
\begin{equation}\label{eq:fill}
 K_i(j)=\omega_i(r)s^{-1/2}\sum_{\sigma=\pm1}
 c_{i,\sigma}(j)\exp\left(\frac{2\pi\ii}{r}L_{i,\sigma}(j)\right).
\end{equation}
The right hand side of \eqref{eq:fill} extends \(K_i\) from \(\J_r\) to
an odd function on \(\Z/r\Z\).
\end{lemma}

\begin{proof}
Suppress the index \(i\), and write \(p=p_i,\ q=q_i\).
Fix a word for \(G=S\phi_{\mathbf s_i}\) in \(\mathrm{SL}_2(\Z)\).
Its first column is \((-q,p)^{\mathsf t}\).
On functions on \(\Z/r\Z\) replace \(S,T\) by
\[
 (\cF f)(x)=r^{-1/2}\sum_{y\bmod r}q_r^{-xy}f(y),\qquad
 (\cU f)(x)=q_r^{\bar 2 x^2}f(x).
\]
Both commute with reflection. In the odd basis
\((\delta_j-\delta_{-j})/\sqrt2\), \(j\in\J_r\), their matrices
are \(-\ii\Sp,\Tp\). Thus the difference of columns \(1,-1\)
of the full word, evaluated at \(j\), gives \(K_i(j)\) up to one
unit scalar and is odd in \(j\).

Since \(s\equiv1\pmod D\) and \(6p\mid D\), the integer \(s\) is odd
and \(s\equiv1\) modulo \(3\), \(2\) and \(p\). In particular \(s\) is
coprime to \(6p\), so \(2\) and \(p\) are invertible modulo \(s\), and
\(\bar2=(r+1)/2=(3s+1)/2\) satisfies \(\bar2\equiv2\pmod3\) and
\(2\bar2\equiv1\pmod s\).
For \(s>1\), let \(\bar3\) represent the inverse of three modulo \(s\).
Since \(s\equiv1\pmod3\), we have \(s+3\bar3\equiv1\pmod{3s}\), so
\[
 q_r^x=e(x/3)\psi_s(x),\qquad
 \psi_s(x)=e(\bar3x/s),
\]
where fractions inside \(\psi_s\) have denominators coprime to \(s\)
and are taken modulo \(s\).
For \(s=1\) use the trivial character and the identity operator on
a one-dimensional space. Under the Chinese remainder identification
\(\Z/r\Z\cong\Z/3\Z\times\Z/s\Z\) both generators split as tensor
products, \(\cF=\cF_3\otimes\cF_s\) and \(\cU=\cU_3\otimes\cU_s\).
On functions on \(\Z/3\Z\) and on \(\Z/s\Z\), respectively, the factors are
\[
 (\cF_3f)(x)=3^{-1/2}\sum_{y\bmod3}e(-xy/3)f(y),\qquad
 (\cU_3f)(x)=e(2x^2/3)f(x),
\]
\[
 (\cF_sf)(x)=s^{-1/2}\sum_{y\bmod s}\psi_s(-xy)f(y),\qquad
 (\cU_sf)(x)=\psi_s(x^2/2)f(x).
\]
This follows from \(q_r^x=e(x/3)\psi_s(x)\), \(r^{-1/2}=3^{-1/2}s^{-1/2}\),
and the two congruences for \(\bar2\).
Denote the word on the first factor by
\(\Phi_i\), independent of \(s\), and the second by \(M_s\).
We write \(\Phi_i(x,y)=(\Phi_i\delta_y)(x)\) for the entry of \(\Phi_i\)
in row \(x\) and column \(y\), where \(x,y\in\Z/3\Z\).

We need only two columns of \(M_s\). For \(s>1\) and \(a,b\in\Z/s\Z\) put
\[
 (W(a,b)f)(x)=\psi_s(a(x-b/2))f(x-b).
\]
Substituting \(y=z+b\) in the Fourier sum, and expanding
\((x-b)^2/2\) in the twist, gives the identities
\[
 \cF_sW(a,b)\cF_s^{-1}=W(-b,a),\qquad
 \cU_sW(a,b)\cU_s^{-1}=W(a+b,b).
\]
They hold exactly, with no scalar factor. Thus conjugation by \(M_s\)
acts on \((a,b)\) through the matrix \(G\), and
\(M_s W(1,0)=W(-q,p)M_s\) is an identity of operators. A scalar
factor here would change the recurrence below. Applied to \(\delta_\sigma\),
this gives, for \(v_\sigma=M_s\delta_\sigma\),
\[
 v_\sigma(x+p)=\psi_s(-q(x+p/2)-\sigma)v_\sigma(x).
\]
The exponent equals \(L_{i,\sigma}(x+p)-L_{i,\sigma}(x)\).
Since \(p\) is invertible modulo \(s\), the recurrence determines the
column from its value at zero. It follows that
\(v_\sigma(x)=v_\sigma(0)\psi_s(L_{i,\sigma}(x))\).
Unitarity gives
\(|v_\sigma(0)|=s^{-1/2}\), and reflection gives
\(v_1(0)=v_{-1}(0)\). Absorbing this common phase, we obtain
\begin{equation}\label{eq:modfill}
 K_i(j)=\omega_i(r)s^{-1/2}\sum_{\sigma=\pm1}
 \sigma\Phi_i(j\bmod3,\sigma\bmod3)\psi_s(L_{i,\sigma}(j)).
\end{equation}
This holds for \(s=1\) as well.

For any rational \(L\) with \((s-1)L/3\in\Z\) and denominator
coprime to \(s\), the integer \((1-s)L/3\) represents \(L/3\)
modulo \(s\). Hence
\begin{equation}\label{eq:char}
 \psi_s(L)=e(-L/3)e(L/r).
\end{equation}
For \(L=L_{i,\sigma}(j)\) with \(j\in\Z\) the hypotheses hold: the number
\((s-1)L/3=(s-1)(-qj^2-2\sigma j)/(6p)\) is an integer because
\(6p\mid s-1\), and the denominator of \(L\) divides \(2p\), which is
coprime to \(s\). Applying \eqref{eq:char} to this \(L\) gives \eqref{eq:fill} with
\[
 c_{i,\sigma}(j)=
 \sigma\Phi_i(j\bmod3,\sigma\bmod3)e(-L_{i,\sigma}(j)/3).
\]
This has period \(D\) since \(6p_i\mid D\).
\end{proof}

\subsection{Proof of Proposition~\ref{prop:grid}}

\begin{proof}[Proof of Proposition~\ref{prop:grid}]
Expand all filling and edge coefficients in Theorem~\ref{thm:glue}.
We describe the summand for fixed signs and sum over the signs at the end.

\emph{Vertices.}
Put \(x_v=j_v/r\), \(N_v=2g_v-2+d_v+n_v\), and
\[
 \beta_v=-\sum_{i\text{ at }v}\frac{q_i}{2p_i},\qquad
 \lambda_v=-\sum_{i\text{ at }v}\frac{\sigma_i}{p_i}.
\]
Apart from the periodic coefficients and the common phases in
\eqref{eq:fill}, the vertex contributes
\[
 s^{-n_v/2}\Sp_{1j_v}^{-N_v}
 e\bigl(r\beta_v x_v^2+\lambda_v x_v\bigr).
\]
By \eqref{eq:orb-bound}, \(|\lambda_v|\le\sum_i1/p_i\le N_v\).
For \(N_v=0\) the linear term vanishes. Otherwise
Lemma~\ref{lem:vertex} and \eqref{eq:shiftgrid} introduce one variable
\(y_v=u_v/r\), with \(t_v=(N_v+\lambda_v)/2\) and \(\tau_v t_v\in\Z\).
The new weight is \(P_{N_v}(t_v+ry_v/\tau_v,r)\), the new quadratic
phase is \(\beta_v x_v^2-2x_vy_v/\tau_v\), and the additional prefactor
is \((-\ii\sqrt r)^{N_v}/r\).

\emph{Edges.}
The word \eqref{eq:edgeword} contributes \(n_e-1\) intermediate
indices in \(\J_r\), with the two end indices fixed by the incident
vertices and equal for a loop. For each pair of successive indices
use the sine formula, and for each twist use
\(j^2\equiv j\bmod2\). Explicitly,
\[
 \Sp_{jk}=\frac{1}{\ii\sqrt r}\sum_{\epsilon=\pm1}
           \epsilon\,e\bigl(r\epsilon(j/r)(k/r)\bigr),\qquad
 \Tp_{jj}^a=(-1)^{aj}e\bigl(r(a/2)(j/r)^2\bigr).
\]
Here \(e(\cdot)\) is the exponential \(e(u)=\exp(2\pi\ii u)\) defined
above, not the edge \(e\).
Thus the edge contributes \(r^{-n_e/2}\) times quadratic exponentials
with constant or periodic coefficients, up to its common phase.

\emph{Assembly.}
The original and intermediate labels divided by \(r\) lie in \((0,1)\).
Together with the intervals in \eqref{eq:shiftgrid} these give a fixed
box of dimension
\(|\mathcal V|+\sum_e(n_e-1)+|\mathcal V_+|\).
Parity, twist signs, filling coefficients \(c_{i,\sigma_i}\), and
the congruences on the \(u_v\) are periodic in the integer indices.
Expand them using
\[
 \mathbf 1_{b\equiv h\bmod m}
   =\frac1m\sum_{a=0}^{m-1}e(-ah/m)e\bigl(r(a/m)(b/r)\bigr).
\]
This adds only rational linear terms to the phase. Expanding the
product of the weights in powers of \(r\) gives the factors \(r^m p(x)\)
in \eqref{eq:Zgrid}.

Finally \(s^{-n_v/2}=3^{n_v/2}r^{-n_v/2}\). The total power of \(r\)
outside the sum is
\[
 \tfrac12\sum_v(N_v-n_v)-|\mathcal V_+|-\tfrac12 n_{\mathcal E}
 =\vartheta,
\]
and \(c_0=3^{(\sum_v n_v)/2}\).
The phases \(\omega_i(r),\xi_{e,r}\) are independent of every sign
and label. Factoring them out and adding all terms gives
\eqref{eq:gridresult}, including at \(r=3\).
\end{proof}

For a single closed Seifert piece with \(\chi_v\le0\) the grid
has dimension one if \(2g-2+n=0\), and dimension two if
\(2g-2+n>0\). For two copies of \(\Sigma_{1,1}\times S^1\) glued along their boundary
tori by \(S\circ\iota\), the edge has \(n_e=1\) and both vertices
require inversion, so \(d=2+0+2=4\) and \(\vartheta=-3/2\).

\section{Exact vanishing and leading terms of quadratic exponential sums}
\label{sec:analytic}

The sum in \eqref{eq:Zgrid} is defined for every positive integer $r$. Its summands
may cancel to all orders on a residue class. To use the value at $r=3$,
we must show that such cancellation implies vanishing at every level of
the class. We represent the normalized sum by a constant and a Laplace
integral whose integrand has a convergent expansion at the origin.

In this section and the next, $C$, $C_0$,
$C_1$, $C_2$ denote positive constants independent of the level whose
values may change from one occurrence to the next, unless stated otherwise. As in Section~\ref{sec:grid}, a box $\Bx\subset
\R^d$ is a product of bounded intervals of positive length with
integer endpoints. Each endpoint may be included or omitted. We write
$\mathcal G_r(\Bx)=\Bx\cap r^{-1}\Z^d$.

\begin{theorem}\label{thm:dichotomy}
Let $d\ge1$, let $I$ be a finite set and let $E\subset\Q$ be a finite
set of rational numbers. For each $\alpha\in I$, let
$\Bx_\alpha\subset\R^d$ be a box, $p_\alpha$ a complex
polynomial, $Q_\alpha$ a rational polynomial of degree at most two,
$c_\alpha\in\C$ and $m_\alpha\in\Z$. For each $\Upsilon\in E$, let
$c_\Upsilon\in\C$ and $m_\Upsilon\in\Z$. For positive integers
$r$, put
\[
 Z_r=\sum_{\alpha\in I}c_\alpha r^{m_\alpha}
       \sum_{x\in\mathcal G_r(\Bx_\alpha)}
                  p_\alpha(x)e\bigl(rQ_\alpha(x)\bigr)
     +\sum_{\Upsilon\in E}c_\Upsilon r^{m_\Upsilon}e(\Upsilon/r).
\]
There is an integer $P_0>0$ such that, on each residue class $a$ modulo
$P_0$, one and only one of the following holds.
\begin{itemize}
\item[\rm(a)] For every positive integer $r\equiv a\pmod{P_0}$, we have $Z_r=0$.
\item[\rm(b)] For some $k\in\Z$, $\ell\in\Z_{\ge0}$ and
$c\in\C\setminus\{0\}$, we have
\[
 Z_r\sim c\,r^{k/2}(\log r)^\ell
       \qquad (r\longrightarrow\infty,\quad r\equiv a\pmod{P_0}).
\]
\end{itemize}
If $d=1$, then $\ell=0$ in {\rm(b)}.
\end{theorem}

Thus one nonzero value on the class gives
$|Z_r|\ge (|c|/2)r^{k/2}(\log r)^\ell$ for all sufficiently large
$r$ in that class. Example~\ref{ex:gauss} exhibits both alternatives
for the same sum. For the sums of Proposition~\ref{prop:grid} the set
$E$ is empty; the terms indexed by $E$ arise in
Lemma~\ref{lem:positive}.

\subsection{An exact Laplace integral on each residue class}
\label{vc5:laplace}
We first give the integral formula and deduce the theorem. We use the
branches of $\sqrt t$ and $\log t$ that are real for $t>0$.

\begin{proposition}\label{vc5:exact}
For the sums of Theorem~\ref{thm:dichotomy} there are integers $\kappa$
and $P_0>0$ such that for every class $a$ modulo $P_0$ and every
positive integer $r\equiv a\pmod{P_0}$,
\begin{equation}\label{vc5:lap}
 r^{-\kappa}Z_r=b_a+\int_0^\infty e^{-rt}F_a(t)\,dt .
\end{equation}
Here $b_a\in\C$ and $F_a$ is holomorphic on the sector
$|\arg t|<\pi/4$. There is a constant $C$ such that
$|F_a(t)|\le C\exp\bigl(C|t|^{1/2}\bigr)$ for $|t|\ge1$ in this
sector. For small $t$ in this sector,
\[
 F_a(t)=t^{-1/2}\sum_{j=0}^d(\log t)^j H_{a,j}(\sqrt t),
\]
where the functions $H_{a,j}$ are holomorphic in a disk about zero.
If $d=1$, then $H_{a,j}=0$ for $j\ge1$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy} assuming Proposition~\ref{vc5:exact}]
By the expansion at zero and the growth bound, $e^{-t}|F_a(t)|$ is
integrable on $(0,\infty)$. For $r\ge1$ the integrand in
\eqref{vc5:lap} is dominated by this function, so the integral tends
to zero as $r\to\infty$. If $b_a\ne0$, this
gives (b) with $k=2\kappa$ and $\ell=0$. Suppose $b_a=0$. If all the
Taylor coefficients of the $H_{a,j}$ vanish, $F_a$ vanishes near zero
and hence on the sector by the identity theorem. Formula~\eqref{vc5:lap}
then gives (a), including the smallest positive member of the class.

Otherwise let $n_0$ be the least degree with a nonzero coefficient, and
let $\ell$ be the greatest $j$ with a nonzero coefficient $A_0$ in degree
$n_0$. Put $\mu=(n_0+1)/2$. Substitution of $u=rt$ gives
\[
 \int_0^\infty e^{-rt}t^{\mu-1}(\log t)^j\,dt
   =r^{-\mu}\int_0^\infty e^{-u}u^{\mu-1}(\log u-\log r)^j\,du .
\]
The terms of higher degree near zero contribute
$O(r^{-\mu-1/2}(1+\log r)^d)$, by the same substitution. For
$\epsilon>0$ and $r\ge1$ the part of the integral over $t\ge\epsilon$
is at most $e^{-(r-1)\epsilon}\int_0^\infty e^{-t}|F_a(t)|\,dt$, since
$e^{-rt}\le e^{-(r-1)\epsilon}e^{-t}$ there. If $\ell\ge1$, the terms of
degree $n_0$ with $j<\ell$, and the terms of the binomial expansion of
$(\log u-\log r)^\ell$ other than $(-\log r)^\ell$, contribute
$O(r^{-\mu}(1+\log r)^{\ell-1})$. Since the expansion at zero is used
only on $(0,\epsilon]$, the model integrals above are also taken over
$(0,\epsilon]$; their parts over $[\epsilon,\infty)$ are exponentially
small in $r$ by the same bound. Thus (b) holds with
$k=2\kappa-n_0-1$ and $c=(-1)^\ell\Gamma(\mu)A_0\ne0$, where $\Gamma$ is the
gamma function.
If $d=1$, then all $H_{a,j}$ with $j\ge1$ vanish, so $\ell=0$.
\end{proof}

\subsection{A summable form of Poisson summation}\label{vc5:poisson}
Fix one box $\Bx$ and polynomials $p,Q$ as in the theorem.
Write $\Xi_r$ for the corresponding inner sum. We integrate by parts
before studying the oscillatory integrals. This puts all the decay in
the Fourier index into scalar coefficients.

For a closed coordinate face $A$ of $\overline{\Bx}$, including
the whole box, use its free coordinates $x$. For an integer vector $m$
in these coordinates put
\[
 q(x)=Q|_A(x)-m\cdot x,\qquad
 I_{A,m}[w](r)=\int_A w(x)e(rq(x))\,dx .
\]
Integration at a vertex means evaluation. We always use ordinary
Lebesgue measure in the free coordinates.
\begin{lemma}\label{vc5:parts}
There is an expansion valid for every positive integer $r$,
\begin{equation}\label{vc5:series}
 r^{-d}\Xi_r=\sum_\beta \varkappa_\beta r^{-h_\beta}
                     I_{A_\beta,m_\beta}[w_\beta](r),
 \qquad \sum_\beta |\varkappa_\beta|<\infty .
\end{equation}
The coefficients and indices are independent of $r$. The $h_\beta$
are nonnegative integers in a finite set and the $w_\beta$ belong
to a finite set of polynomials.
\end{lemma}

\begin{proof}
First give both endpoints of each interval weight $1/2$. For a smooth
function $f$ on $[y_0,y_1]$ with integer endpoints, the resulting formula is
\[
 \frac1r\sum_{j=0}^{r(y_1-y_0)}{}'f(y_0+j/r)
 =\int_{y_0}^{y_1} f(x)\,dx
       +2\sum_{\nu\ge1}\int_{y_0}^{y_1} f(x)\cos(2\pi r\nu x)\,dx .
\]
To see this, put $L=y_1-y_0$ and extend $f(y_0+x)$ evenly to $[-L,L]$
and then periodically. Its Fourier series converges absolutely, by
two integrations by parts. Averaging over the $2rL$ equally spaced
points of one period retains the modes divisible by $2rL$.
Multiplication by $L$ gives the formula.

For $\nu\ge1$ write $\lambda=2\pi r\nu$. Then
\[
 \int_{y_0}^{y_1} f(x)\cos(\lambda x)\,dx
 =\frac{f'(y_1)-f'(y_0)}{\lambda^2}
    -\frac1{\lambda^2}\int_{y_0}^{y_1} f''(x)\cos(\lambda x)\,dx .
\]

Apply these identities in each coordinate to $f=p\,e(rQ)$.
Each differentiated weight is a polynomial in the coordinates and $r$
times $e(rQ)$. Its degree in $r$ is at most the number of derivatives.

Thus each positive $\nu_i$ contributes $\nu_i^{-2}$ times a constant,
and the remaining powers of $r$ are nonpositive. The mixed derivatives
have order at most two in each coordinate. This gives only finitely many
polynomial weights. The product of the factors $(1+\nu_i)^{-2}$ is
summable, justifying iteration and expansion of the remaining cosines
into exponentials.

To impose the prescribed endpoints, add or subtract half the endpoint
value in each coordinate. In the normalized sum each such correction
contributes $1/(2r)$ up to sign. Applying the same argument on the
resulting faces proves~\eqref{vc5:series}.
\end{proof}

\subsection{Densities of quadratic phases on faces}\label{vc5:density}
Fix $A,m,q$ as above. On each subface $B$ of $A$, including $A$
itself, restrict this same $q$, retaining its constant term.
When $q|_B$ is nonconstant, write $\Dn_B[w]$ for the density of
the image of $w(x)\,dx$ under $q|_B$. Thus for a test function $\psi$,
\[
 \int_{\R}\psi(s)\Dn_B[w](s)\,ds=\int_B\psi(q(x))w(x)\,dx .
\]
For constant $q|_B=\sigma$ the image is the point mass at $\sigma$ with weight
$\int_B w$. In that case set $\Dn_B[w]=0$ off $\sigma$ and account for the
mass separately when integrating.

Let $S_B$ consist of the critical values of $q$ on the affine spans of
$B$ and all its subfaces. In particular, we include the values at
vertices. A critical point may lie outside the face.

\begin{lemma}\label{vc5:lattice}
There is an integer $D_0>0$, depending only on $\Bx,Q$, such
that all the sets $S_B$ lie in $\Lambda=D_0^{-1}\Z$ and have
bounded cardinality. For smooth $w$, the density is smooth off $S_B$.
For every $\delta>0$ there is a constant $C_\delta$, independent of
$A,B,m,w$, such that for real $s$ at distance at least $\delta$ from
$\Lambda$,
\[
 |\Dn_B[w](s)|\le C_\delta\sup_B|w|.
\]
\end{lemma}
\begin{proof}
In the free coordinates of $B$ the phase has the form
$q(x)=x^{\mathsf T}Hx/2+\mathbf g\cdot x+g_0$, with $H$ symmetric and rational.
Only finitely many Hessians occur. The entries of $\mathbf g,g_0$ have bounded
denominators.

If $Hx_*=-\mathbf g$ is solvable, choose $x_*$ by a fixed rational
right inverse on the image of $H$. Then $|x_*|\le C|\mathbf g|$ and $q(x_*)$
has bounded denominator. The value is independent of the solution.
Each face thus contributes at most one value.

For a nonconstant phase the zero set of its gradient has measure zero.
Off that set a change of one coordinate to $q$ gives absolute continuity.
Above any $s\notin S_B$ every point of the fiber has a nonzero derivative
in a direction free on the smallest face containing the point. Using that
coordinate and a partition of unity gives smoothness across $s$, also at
the boundary of the box.

If $|\mathbf g|$ is large, a coordinate corresponding to a largest $|g_i|$ has
$|\partial_i q|\ge |g_i|/2$ throughout $B$. Changing that coordinate to
$q$ gives the asserted bound by integration over the remaining coordinates.

For bounded $\mathbf g$ there are finitely many phases up to the additive constant,
since the linear coefficients lie in a fixed lattice. For each such phase
the density with weight one is bounded on its compact range a distance
at least $\delta$ from its critical values on all faces. Translation of
the range preserves this bound. Positivity gives the estimate for $w$.
\end{proof}

We next derive the differential equation for a density on an
$n$-dimensional face $B$. Write $\Delta\prec B$ for its facets and
$\nu_\Delta$ for their outward unit normals. Suppose the vector field
$V$ in the free coordinates satisfies $V\cdot\nabla q=\lambda(q)$
for an affine function $\lambda$. On a real interval disjoint from
$S_B$ the divergence theorem gives
\begin{equation}\label{vc5:div}
 \frac{d}{ds}\bigl(\lambda(s)\Dn_B[w](s)\bigr)
 =\Dn_B[\operatorname{div}(wV)](s)
   -\sum_{\Delta\prec B}\Dn_\Delta[w\,V\cdot\nu_\Delta](s).
\end{equation}
This follows by integrating the divergence of $\psi(q)wV$ with $\psi$
supported in the interval. Constant faces contribute only at excluded
values.

\begin{lemma}\label{vc5:local}
Let $n=\dim B$. For polynomial $w$, the germ of $\Dn_B[w]$ at a real point outside $S_B$
continues along every path in $\C\setminus S_B$. Near each
$\sigma\in S_B$, every continued branch has the form
\[
 \Dn_B[w](\sigma+z)=z^{-1/2}\sum_{j=0}^{n}(\log z)^j H_j(\sqrt z),
 \qquad 0<|z|<1/(2D_0),
\]
with $H_j$ holomorphic for $|u|<(2D_0)^{-1/2}$. The branches of the
two elementary functions are taken with the same argument of $z$.
\end{lemma}

\begin{proof}
We induct on $n$. The assertion for a constant phase follows from our
convention on point masses. If $Hx_*=-\mathbf g$ has no solution, there is a
constant $V\in\ker H$ with $\mathbf g\cdot V=1$. In~\eqref{vc5:div} we then
have $\lambda=1$ and the interior weight $V\cdot\nabla w$ has lower
degree or is zero. Since $\operatorname{div}(wV)=V\cdot\nabla w$, the
density $\Dn_B[w]$ is a primitive of
$\Dn_B[V\cdot\nabla w]-\sum_{\Delta\prec B}\Dn_\Delta[w\,V\cdot\nu_\Delta]$.
This reduces the assertion to taking primitives of $\Dn_B[V\cdot\nabla w]$,
which is covered by induction on the degree of $w$, and of the facet
densities, which are covered by induction on $n$. Thus the induction is
on $n$ and, for fixed $n$ in the case without a solution of
$Hx_*=-\mathbf g$, on the degree of $w$.

Otherwise take $V=(x-x_*)/2$ and put $s_*=q(x_*)$, so $\lambda(s)=s-s_*$.
Decompose $w$ into homogeneous polynomials about $x_*$. For a part $w_l$
of degree $l$ let $h=(n+l)/2$. Equation~\eqref{vc5:div} becomes
\begin{equation}\label{vc5:euler}
 \left((s-s_*)\frac d{ds}+1-h\right)\Dn_B[w_l](s)
 =-\frac12\sum_{\Delta\prec B}
     \Dn_\Delta[w_l(x)(x-x_*)\cdot\nu_\Delta](s).
\end{equation}
The right hand side continues by induction. Solving this first order
equation gives real analyticity at the starting point and continuation
along the stated paths.

At $\sigma\ne s_*$ the integrating factor is regular and nonzero. At
$\sigma=s_*$ the homogeneous solution is a multiple of $z^{h-1}$.

On a term $z^\eta P(\log z)$ the operator on the left acts on $P$
by $P\mapsto P'+(\eta+1-h)P$. Its inverse on polynomials preserves
degree unless $\eta=h-1$, when one integration raises the degree by
one.

All exponents belong to $\{-1/2,0,1/2,\ldots\}$, and $h-1$ belongs
to the same set. For $\varrho=\eta+1-h\ne0$ the inverse sends $P$ to
$\sum_{j=0}^{\deg P}(-1)^j \varrho^{-j-1}P^{(j)}$. Since $|\varrho|\ge1/2$ and
the degrees are bounded by $n$, termwise solution preserves convergence
on smaller closed disks. Ordinary primitives have the same property.
The spacing of $\Lambda$ keeps every other singularity outside the
stated disk. This proves the expansion and the bound on the logarithmic
degree.
\end{proof}

\subsection{Uniform bounds for the continued densities}\label{vc5:uniform}
The critical point in~\eqref{vc5:euler} can move arbitrarily far from
the box as $m$ varies. To obtain a bound independent of $m$, we transport
the weight along a coordinate whenever a linear coefficient is large.
The transport introduces holomorphic weights on facets. For this reason
we estimate a polynomial by its supremum on a complex polydisc, with
no factor depending on its degree.

Here is the transport identity we use.

\begin{lemma}\label{vc5:transport}
Let $B$ be a face and $V$ a vector field in its free coordinates with
$V\cdot\nabla q=\lambda(q)$ for an affine function $\lambda$, as
in~\eqref{vc5:div}. Let $s_0$ and $z$ be in a real interval disjoint
from $S_B$ and the zeros of $\lambda$.
Suppose $W_{s,z}(x)$ is smooth for $s$ between $s_0$ and $z$, with
$W_{z,z}=w$, and satisfies
\[
 \lambda(s)\partial_s W_{s,z}+\operatorname{div}(V W_{s,z})
                         -\lambda'(s)W_{s,z}=0 .
\]
Then
\begin{equation}\label{vc5:move}
 \Dn_B[w](z)=\Dn_B[W_{s_0,z}](s_0)
 -\sum_{\Delta\prec B}\int_{s_0}^{z}
 \Dn_\Delta[(V\cdot\nu_\Delta)W_{s,z}](s)\,\frac{ds}{\lambda(s)} .
\end{equation}
\end{lemma}
\begin{proof}
Apply the product rule to \eqref{vc5:div} with the varying weight
$W_{s,z}$. The interior term is the density of
$\lambda\partial_sW_{s,z}+\operatorname{div}(VW_{s,z})-\lambda'W_{s,z}$,
which vanishes. This leaves
\[
 \frac{d}{ds}\Dn_B[W_{s,z}](s)
 =-\frac1{\lambda(s)}
 \sum_{\Delta\prec B}\Dn_\Delta[(V\cdot\nu_\Delta)W_{s,z}](s).
\]
Integrate and use $W_{z,z}=w$.
\end{proof}

For a polynomial $w$ in the free coordinates of $B$, let $\|w\|_R$
denote its supremum on the closed complex polydisc $|x|_\infty\le R$.
We use the maximum norm also for the vector $\mathbf g$ of linear coefficients.

\begin{lemma}\label{vc5:bound}
Fix $\delta>0$. There is a polynomial $R(T)\ge1$ for $T\ge1$ with
the following property. Let $\gamma$ be a piecewise smooth path of
length at most $T$ starting at a real point $s_0$ and staying at distance
at least $\delta$ from $\Lambda$. For every face $B$, every $m$ and
every polynomial $w$, the continuation from $s_0$ along $\gamma$ satisfies
\[
       |\Dn_B[w](z)|\le R(T)\|w\|_{R(T)}
       \qquad (z\text{ along }\gamma).
\]
The polynomial depends only on $\delta,\Bx,Q$.
\end{lemma}

\begin{proof}
We induct on the dimension $n$ of $B$. For a constant phase the density
along the path is zero. Assume the result for the facets. Use their
bound with $\delta/2$ and $T+1$, and denote its polynomial radius by
$R_0$. Enlarge $R_0$ to contain the box in its interior. We can use
the same polynomial for all facets.

The facet estimate extends the continued functional $\Dn_\Delta[\,\cdot\,](s)$
to weights holomorphic on a neighborhood of the polydisc of radius $R_0$.
To see this, approximate the weight by its Taylor polynomials there. The estimate
gives uniform convergence along the path and on small disks about its
points, by appending a short segment to each initial subpath. For a
holomorphic family of weights the convergence is locally uniform also
in the parameters. On the real interval near $s_0$ the limit agrees
with the original density by Lemma~\ref{vc5:lattice}.

We now continue the right hand side of~\eqref{vc5:move}. For each $z$
take $s$ on the subpath from $s_0$ to $z$. It suffices to construct
$W_{s,z}$ holomorphic near these pairs and on the polydisc of radius
$R_0$, with branches continued along the path.

In a neighborhood of any
endpoint we keep the earlier part of the integration path fixed and vary
the last short segment. The preceding paragraph gives holomorphic
dependence in the facet integrals. The first term is an integral on
the original real fiber at $s_0$. Thus the formula, valid initially on
the real interval, gives the required continuation by uniqueness.
In particular, no estimate for a continued density in dimension $n$
with a nonpolynomial weight is needed at this step.

\emph{A large linear coefficient.}
Write $q_i=\partial_i q$ and $q_{ii}=\partial_i^2 q$. Choose $i$
with $|g_i|=|\mathbf g|_\infty$. Suppose
\[
             |g_i|>C_0(1+R_0+T),
\]
where $C_0$ is sufficiently large for the finitely many Hessians.
On the polydisc of radius $R_0+2$ we have $|q_i|\ge |g_i|/2$.

Use $V=e_i/q_i$, where $e_i$ is the $i$th coordinate vector, and
$\lambda=1$. The time-$u$ flow $\Phi_u$ of $V$ satisfies
$q(\Phi_u(x))=q(x)+u$ and moves only the $i$th coordinate. Solving
this quadratic equation gives
\[
 \Phi_u(x)=x+
   \frac{2u\,e_i}{q_i(x)\bigl(1+\sqrt{1+2q_{ii}u/q_i(x)^2}\bigr)},
 \qquad
 \det\Phi_u'(x)=\bigl(1+2q_{ii}u/q_i(x)^2\bigr)^{-1/2}.
\]

The square root equals one at $u=0$. For $|u|\le T+1$ we have
$|2q_{ii}u/q_i^2|\le8|q_{ii}|(T+1)/|g_i|^2$.
Choose $C_0$ large enough to make this at most $1/2$ and the
displacement at most $4(T+1)/|g_i|\le1$. Then the determinant has
modulus at most two. With $u=z-s$ put
\[
             W_{s,z}(x)=w(\Phi_u(x))\det\Phi_u'(x).
\]

Differentiation of the pullback of $w(x)\,dx$ along the flow gives
$\partial_u W=\operatorname{div}(VW)$, as is also seen from the
displayed formulas. Lemma~\ref{vc5:transport} therefore applies.
Both $W_{s,z}$ and $(V\cdot\nu_\Delta)W_{s,z}$ on the required
polydiscs are bounded by $C\|w\|_{R_0+2}$.

\emph{The remaining linear coefficients.}
We now have $|\mathbf g|_\infty\le C_0(1+R_0+T)$. If there is no critical point,
choose a vector $v$ from a fixed rational basis of $\ker H$ with
$\mathbf g\cdot v\ne0$. The nonzero values of $\mathbf g\cdot v$ are bounded away
from zero by rationality and bounded denominators. Take
$V=v/(\mathbf g\cdot v)$, $\lambda=1$ and $W_{s,z}(x)=w(x+(z-s)V)$.
Here the translation has size at most $CT$.

If there is a critical point, use the choice $x_*$ of
Lemma~\ref{vc5:lattice} and the vector field of~\eqref{vc5:euler}.
For $s_*=q(x_*)$ put
\[
 W_{s,z}(x)=
 \left(\frac{z-s_*}{s-s_*}\right)^{n/2-1}
 w\left(x_*+\left(\frac{z-s_*}{s-s_*}\right)^{1/2}(x-x_*)\right).
\]
Use the difference of the continued logarithms at $z$ and $s$ to
define the powers. Direct differentiation gives the transport equation
with $\lambda(s)=s-s_*$. The ratio and its reciprocal have modulus
at most $1+T/\delta$. Also $|x_*|_\infty\le C(1+R_0+T)$ and
$|s-s_*|^{-1}\le\delta^{-1}$, since $s_*\in S_B\subset\Lambda$ by
Lemma~\ref{vc5:lattice} and the path stays at distance at least
$\delta$ from $\Lambda$.

In all cases the arguments of $w$ stay in a polydisc of polynomial
radius in $T$. Thus there is a polynomial $L(T)$ such that for all
pairs $s,z$ in order along the path,
\[
 \|W_{s_0,z}\|_{R_0}+
 \max_{\Delta\prec B}
 \left\|\frac{(V\cdot\nu_\Delta)W_{s,z}}{\lambda(s)}
                   \bigg|_{\Delta}\right\|_{R_0}
 \le L(T)\|w\|_{L(T)} .
\]
Lemma~\ref{vc5:lattice} bounds the first term of~\eqref{vc5:move}
on the real fiber. The induction hypothesis bounds each integrand
on the path. With $2n$ facets this gives
\[
 |\Dn_B[w](z)|\le (C_\delta+2nT R_0)L(T)\|w\|_{L(T)} .
\]
Enlarging the polynomial radius to dominate the prefactor completes
the induction.
\end{proof}

We need the same uniformity for the local expansions on the two sides
of a critical value. A fixed number of turns about that value separates
the powers of the logarithm.

\begin{lemma}\label{vc5:circle}
Fix $0<\rho<1/(4D_0)$ and a finite collection of polynomial weights.
For $\sigma\in S_B$ start with either real germ at $\sigma\pm\rho$,
using argument $0$ on the right and $\pi$ on the left. In
Lemma~\ref{vc5:local} the functions $H_j$ are bounded on
$|u|\le\sqrt\rho$ independently of $A,B,m,\sigma$ and the chosen weight.
\end{lemma}
\begin{proof}
On $|z|=\rho$ the translated circle $\sigma+z$ stays at least $\rho$
from $\Lambda$. Lemma~\ref{vc5:bound} bounds the continuation through
$2n+2$ turns by a common constant. For $z=\rho e^{\ii\theta}$ vary
$\theta$ over an interval of length $4\pi$ beginning at the prescribed
argument.

At $\theta+4\pi k$, $0\le k\le n$, the square root is unchanged.
After multiplication by $\sqrt z$ the values are those of a polynomial
of degree at most $n$ at the points $\log\rho+\ii\theta+4\pi\ii k$.
The differences of the nodes are fixed and the nodes are bounded.
Interpolation bounds each coefficient $H_j(\sqrt z)$ uniformly. The
square root traverses the whole circle, so the maximum principle gives
the assertion.
\end{proof}

\subsection{Contour deformation and summation}\label{vc5:contour}
On each interval of regular values, the density continues to the upper
half-plane. The difference between the continuations from adjacent
intervals will be the integrand in a Laplace integral. We use the
sector $|\arg t|<\pi/4$ throughout this subsection.

\begin{lemma}\label{vc5:jumps}
For $r>0$ and a polynomial $w$ one has
\begin{equation}\label{vc5:jump}
 I_{A,m}[w](r)=\sum_{\sigma\in S_A}e(r\sigma)
       \left(b_\sigma+\int_0^\infty e^{-rt}F_\sigma(t)\,dt\right).
\end{equation}
The functions $F_\sigma$ are holomorphic in the sector and have an
expansion at zero of the form displayed in
Proposition~\ref{vc5:exact}. For $w$ in a fixed finite
set, the $b_\sigma$ are uniformly bounded, the holomorphic coefficients
are uniformly bounded on a common disk about zero, and a common polynomial
bounds $|F_\sigma(t)|$ for $|t|\ge1$. On compact subsets of the
sector the functions are uniformly bounded. All bounds are independent
of $A,m,\sigma$.
\end{lemma}

\begin{proof}
For constant $q=\sigma$ take $b_\sigma=\int_A w$ and $F_\sigma=0$.
Otherwise take all $b_\sigma=0$. For each component of
$\R\setminus S_A$ continue its density into the upper half-plane.
This continuation is single valued there by Lemma~\ref{vc5:local}
and simple connectivity. On the two unbounded intervals the density
is zero, since its support is compact.

For $\sigma\in S_A$ write
$\Dn^+_\sigma,\Dn^-_\sigma$ for the continuations from the intervals to
the right and left, respectively, and put
\[
 F_\sigma(t)=\frac{\ii}{2\pi}
   \left(\Dn^+_\sigma\left(\sigma+\frac{\ii t}{2\pi}\right)
        -\Dn^-_\sigma\left(\sigma+\frac{\ii t}{2\pi}\right)\right).
\]
Lemma~\ref{vc5:circle} gives the uniform expansion for $|t|<2\pi\rho$,
since the substitution adds a constant to the logarithm and multiplies
the square root by a constant.

For $|t|\ge2\pi\rho$ follow the circle
of radius $\rho$ from the appropriate real starting point to the
direction of $\ii t$, then follow a radius to $\sigma+\ii t/(2\pi)$.
The circular arc is in the closed upper half-plane. The radial segment
has imaginary part at least $\rho/\sqrt2$, so the whole path stays at
distance at least $\rho/\sqrt2$ from $\Lambda$. The path has length at
most $C(1+|t|)$, so Lemma~\ref{vc5:bound}, applied with
$\delta=\rho/\sqrt2$, gives a common polynomial bound.

To verify~\eqref{vc5:jump}, integrate $e(rs)\Dn_A[w](s)$ on each bounded
interval $(s_-,s_+)$ of regular values. Move the segment upwards in a
rectangle of height $Y$, indenting at its lower corners. The small arcs
have integrals $O(\epsilon^{1/2}(1+|\log\epsilon|)^d)$ at radius
$\epsilon$, by Lemma~\ref{vc5:local}.

On the upper edge the continued
density grows at most polynomially in $Y$ for the fixed interval.
To apply Lemma~\ref{vc5:bound}, start at the real point $s_-+\rho$,
follow the circle of radius $\rho$ about $s_-$ to $s_-+\ii\rho$, then the
left vertical ray, and then go horizontally at height $Y$. The points
$s_-$ and $s_+$ lie in $\Lambda$, whose spacing $1/D_0$ exceeds $4\rho$.
Hence $s_-+\rho$ lies in $(s_-,s_+)$, and the whole path stays at distance at
least $\rho$ from $\Lambda$. Its length is at most $C(1+Y)$ for the fixed
interval.
The factor $e^{-2\pi rY}$ makes the upper integral tend to zero.

The left side is traversed upwards and the right side downwards in
the resulting expression for the original integral. Adding the
intervals and setting $s=\sigma+\ii t/(2\pi)$ gives~\eqref{vc5:jump}.
\end{proof}

We now pass from a single integral to the sums in~\eqref{vc5:series}.
For $b\in\C$ and a function $F$ with the holomorphy, growth bound and
expansion displayed in Proposition~\ref{vc5:exact}, write
$\mathcal L(b,F)(r)=b+\int_0^\infty e^{-rt}F(t)\,dt$ for $r>0$.

\begin{lemma}\label{vc5:closure}
Suppose $b_\beta,F_\beta$ satisfy the uniform bounds and expansions of
Lemma~\ref{vc5:jumps}. Let $\sum_\beta |\varkappa_\beta|<\infty$ and let the
$h_\beta$ be bounded nonnegative integers. Then for $r>0$,
\[
 \sum_\beta \varkappa_\beta r^{-h_\beta}\mathcal L(b_\beta,F_\beta)(r)
      =\mathcal L(b,F)(r)
\]
for some $b\in\C$ and some $F$ with the holomorphy, growth bound and
expansion displayed in Proposition~\ref{vc5:exact}.
\end{lemma}
\begin{proof}
Division by $r$ replaces $(b,F)$ by
$\bigl(0,b+\int_0^t F(v)\,dv\bigr)$, by integration by parts.
The primitive exists along the segment from zero since the singularity
is integrable.

Termwise integration sends
$t^{(k-1)/2}(\log t)^j$ to $t^{(k+1)/2}$ times a polynomial in
$\log t$ of degree at most $j$. Its coefficients are bounded in terms
of $d$ since $(k+1)/2\ge1/2$. Cauchy's estimates on the common disk
therefore give uniform bounds for the new coefficients on a smaller
disk. For $|t|\ge1$ take the path from zero to $|t|$ along the positive
axis, then the circular arc to $t$. The arc has length at most
$\pi|t|/4$, so the uniform polynomial growth bound persists.
Only finitely many iterations are needed.

The resulting series of the functions $F_\beta$ and of holomorphic coefficients
converge normally by absolute summability. Near zero a common majorant
is $Ct^{-1/2}(1+|\log t|)^d$ on the positive ray. At infinity the
common polynomial bound is integrable against $e^{-rt}$ for every
$r>0$. We may therefore sum inside the integral. The sum $F$ is bounded
by $\sum_\beta|\varkappa_\beta|$ times this polynomial for $|t|\ge1$,
which implies the growth bound of
Proposition~\ref{vc5:exact}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{vc5:exact}]
Take $P_0$ divisible by the integers $D_0$ of Lemma~\ref{vc5:lattice}
for the finitely many boxes and phases. Choose an integer $\kappa$ with
$\kappa\ge m_\alpha+d$ for all $\alpha\in I$ and $\kappa>m_\Upsilon$ for
all $\Upsilon\in E$.

\emph{The grid sums.}
Apply Lemma~\ref{vc5:parts}
and then Lemma~\ref{vc5:jumps} to each normalized grid sum. On
$r\equiv a\pmod{P_0}$ the phases $e(r\sigma)$ equal $e(a\sigma)$.
Each integral contributes a bounded number of terms, independently
of its index, so their scalar coefficients are absolutely summable.
After multiplication by $r^{-\kappa}$ the remaining inverse powers
have exponents $\kappa-m_\alpha-d+h_\beta$. These are bounded
nonnegative integers. Lemma~\ref{vc5:closure} therefore gives $b_a\in\C$
and a function $F$ with the holomorphy, growth bound and expansion
displayed in the proposition such that $r^{-\kappa}$ times the sum over $\alpha\in I$
in $Z_r$ equals $\mathcal L(b_a,F)(r)$ for every positive integer $r$
in the class.

\emph{The remaining terms.}
Let $\Upsilon\in E$ and put $h=\kappa-m_\Upsilon$, so $h\ge1$. Expand
$e(\Upsilon/r)$ in powers of $1/r$ and use
$r^{-n-h}=\int_0^\infty e^{-rt}t^{n+h-1}\,dt/(n+h-1)!$ for $n\ge0$.
For $r>0$ this gives
\[
 r^{-h}e(\Upsilon/r)
 =\int_0^\infty e^{-rt}G_\Upsilon(t)\,dt,\qquad
 G_\Upsilon(t)=\sum_{n\ge0}\frac{(2\pi\ii\Upsilon)^n t^{n+h-1}}
                        {n!\,(n+h-1)!} .
\]
The interchange of sum and integral is justified, since the sum of the
integrals of the absolute values is $r^{-h}\exp(2\pi|\Upsilon|/r)$.
The series $G_\Upsilon$ is an entire function of $t$, so
$G_\Upsilon(t)=t^{-1/2}H(\sqrt t)$ with $H(u)=uG_\Upsilon(u^2)$ entire.
Since $(n+h-1)!\ge n!$ and
$\sum_n x^n/(n!)^2\le\bigl(\sum_n x^{n/2}/n!\bigr)^2=e^{2\sqrt x}$ for
$x\ge0$, we have
$|G_\Upsilon(t)|\le|t|^{h-1}\exp\bigl(2(2\pi|\Upsilon|\,|t|)^{1/2}\bigr)$.
For $|t|\ge1$ the factor $|t|^{h-1}$ is at most
$\exp\bigl((h-1)|t|^{1/2}\bigr)$, so $G_\Upsilon$ satisfies the growth
bound of the proposition. Put
$F_a=F+\sum_{\Upsilon\in E}c_\Upsilon G_\Upsilon$. Then $F_a$ is
holomorphic on the sector and satisfies the growth bound, and its
expansion at zero is that of $F$ with an entire function of $\sqrt t$
added to the coefficient of $(\log t)^0$. This proves~\eqref{vc5:lap}.

\emph{Dimension one.}
Let $d=1$. We inspect the construction of $(b_a,F)$ in the proofs of
Lemmas~\ref{vc5:jumps} and~\ref{vc5:closure}. The faces of a
one-dimensional box are its closure, an interval \(A\), and the two
endpoints of \(A\). On an endpoint the phase \(q\) is constant, and in
Lemma~\ref{vc5:jumps} it contributes only a constant \(b_\sigma\), with
\(F_\sigma=0\). The same holds on \(A\) if \(q\) is constant there.

Let \(q\) be nonconstant on \(A\). If \(q\) is affine, its derivative is
a nonzero constant, and on its range the density
\(\Dn_A[w]\) is the polynomial \(w\circ q^{-1}\) divided by \(|q'|\).
Outside the range it is zero. Hence each jump in
Lemma~\ref{vc5:jumps} is a polynomial in \(t\).
Otherwise \(q(x)=\tfrac12q''\,(x-x_*)^2+s_*\), where the second derivative
\(q''\) is a nonzero rational constant.
On a regular interval the density is the sum of \(w(x_\pm(s))/|q'(x_\pm(s))|\)
over those inverse branches \(x_\pm(s)=x_*\pm(2(s-s_*)/q'')^{1/2}\) that lie
in \(A\). Here \(|q'(x_\pm(s))|=|q''|\,|x_\pm(s)-x_*|\). Put \(z=s-s_*\).
Each continued branch is therefore \(z^{-1/2}\) times a polynomial in
\(z^{1/2}\). Near a value \(\sigma\ne s_*\) of \(S_A\) it is holomorphic,
since \(z\ne0\) there. At \(\sigma=s_*\) the substitution
\(z=\ii t/(2\pi)\) multiplies \(z^{1/2}\) by a constant. Hence, with
\(s=\sigma+\ii t/(2\pi)\) as in Lemma~\ref{vc5:jumps}, every \(F_\sigma\)
is, near zero, \(t^{-1/2}\) times a holomorphic function of \(\sqrt t\),
with no logarithm.

In the proof of Lemma~\ref{vc5:closure}, division by \(r\) replaces
\((b,F)\) by \(\bigl(0,b+\int_0^tF(v)\,dv\bigr)\). The constant \(b\) equals
\(t^{-1/2}\cdot b\sqrt t\). For \(k\ge0\) the primitive of
\(t^{(k-1)/2}\) is \(\tfrac{2}{k+1}t^{(k+1)/2}\), so no logarithm is
created. A normally convergent sum of expansions without
logarithms has no logarithms, so the expansion of \(F\) has none.
The functions \(G_\Upsilon\) contribute only to the coefficient of
\((\log t)^0\). Hence \(H_{a,j}=0\) for \(j\ge1\).
\end{proof}

\subsection{The quadratic Gauss sum and a logarithmic leading term}\label{vc5:gausssub}
In dimension one the intervals in the Poisson formula can sometimes
be joined before the contour deformation. This gives a direct example
of cancellation on an entire residue class.

\begin{example}\label{ex:gauss}
Take $\Bx=[0,1)$, $p=1$ and $Q(x)=x^2$. For every positive
integer $r$ the two endpoint values agree, so half weights give
\[
 Z_r=\sum_{j=0}^{r-1}e(j^2/r),\qquad
 r^{-1}Z_r=\lim_{N\to\infty}\sum_{m=-N}^N
 e(-rm^2/4)\int_{-m/2}^{1-m/2}e(ry^2)\,dy .
\]
Here we used the cosine formula of Section~\ref{vc5:poisson} and
completed the square. For each parity the intervals tile the real
line, and the factors are $1$ for even $m$ and $\ii^{-r}$ for odd $m$.
In each parity the finite union tends to the real line at both ends.

The Fresnel integral equals $e^{\ii\pi/4}/\sqrt{2r}$, by inserting
$e^{-\epsilon y^2}$ in the Gaussian integral and letting
$\epsilon\downarrow0$. Integration by parts on each tail gives a
bound $O(1/(rR))$ beyond $|y|=R$, uniformly in $\epsilon\ge0$.
Consequently
\[
 Z_r=(1+\ii^{-r})e^{\ii\pi/4}\sqrt{r/2}.
\]
In the notation of~\eqref{vc5:lap} we can take $P_0=4$, $\kappa=1$,
$b_a=0$ and $F_a(t)=(1+\ii^{-a})e^{\ii\pi/4}/\sqrt{2\pi t}$.
For $a=2$ the two contributions cancel. For $a=0,1,3$ the values of
$Z_r/\sqrt r$ are $1+\ii,1,\ii$, respectively.
\end{example}

\emph{A logarithmic leading term.}
The logarithms in Theorem~\ref{thm:dichotomy} also occur. On
$\Bx=[0,1)^2$ take $p=1$ and $Q(x,y)=xy/2$. For the zero
Fourier index, the substitution $s=xy/2$ gives the density
\[
 \Dn_{\overline{\Bx}}[1](s)=
 \int_{2s}^1\frac{2}{x}\,dx=-2\log(2s)
           \qquad (0<s<1/2).
\]
At the origin the left branch vanishes, so the jump
in~\eqref{vc5:jump} is $-(\ii/\pi)\log(\ii t/\pi)$. In this example
the logarithmic term survives summation. Summing the geometric
progression in the second variable gives
\[
 \sum_{j,k=0}^{r-1}e\left(\frac{jk}{2r}\right)
   =r+\sum_{\substack{1\le j<r\\ j\ \mathrm{odd}}}
             \left(1+\ii\cot\frac{\pi j}{2r}\right)
   =\frac{\ii}{\pi}r\log r+O(r).
\]
For the last equality use boundedness of $\cot u-1/u$ on
$(0,\pi/2]$. The sum of the reciprocals of the positive odd
integers less than $r$ is $\tfrac12\log r+O(1)$.

\subsection{Nonvanishing on a progression through level three}\label{vc5:progression}
We return to the gluing sum of Theorem~\ref{thm:glue}. At level three the state
space of the torus is one-dimensional. This determines the alternative
in Theorem~\ref{thm:dichotomy} on the class containing three. The
following lemma serves both cases of Proposition~\ref{prop:splitting}.

\begin{lemma}\label{lem:nonvanishing}
Let $Y$ be a closed graph manifold with a decomposition as in
Theorem~\ref{thm:glue}. Suppose that there are a constant $c_0>0$, a
number $\vartheta$ with $2\vartheta\in\Z$, an even integer $P'>0$ and
a sum $Z_r$ as in Theorem~\ref{thm:dichotomy} such that
\[
 \TV_r(Y)=c_0^2\,r^{2\vartheta}|Z_r|^2
 \qquad\text{for every positive integer } r\equiv3\pmod{P'} .
\]
Then there are an even integer $P>0$, an integer
$\zeta$, an integer $\ell\ge0$ and $b>0$ such that
\[
 \TV_r(Y)\sim b\,r^\zeta(\log r)^{2\ell}
 \qquad (r\longrightarrow\infty,\quad r\equiv3\pmod P).
\]
If $d=1$ for the sum $Z_r$, then $\ell=0$.
\end{lemma}
\begin{proof}
At $r=3$ we have $\J_3=\{1\}$ and $\Sp_{11}=1$.
Each filling coefficient $K_i(1)$ and each edge coefficient $U_e(1,1)$
is the only entry of a unitary matrix. The unique term in the gluing
sum of Theorem~\ref{thm:glue} is therefore a product of numbers of
modulus one, and $\TV_3(Y)=1$. Since $3\equiv3\pmod{P'}$, the
hypothesis at $r=3$ gives $c_0^2\,3^{2\vartheta}|Z_3|^2=1$, so
$Z_3\ne0$.

Let $P_0$ be a period as in Theorem~\ref{thm:dichotomy} for $Z_r$, and
let $P$ be a common multiple of $P'$ and $P_0$; it is even since $P'$
is. Alternative (a) is impossible on the class of $3$ modulo $P_0$, so
(b) holds there. Restricting (b) to $r\equiv3\pmod P$, where the
hypothesis also holds, and squaring the modulus gives the assertion
with $b=c_0^2|c|^2$, $\zeta=2\vartheta+k$ and the same $\ell$ as in (b). If $d=1$,
then $\ell=0$ by Theorem~\ref{thm:dichotomy}.
\end{proof}

\section{Proof of the main theorem and applications}\label{sec:main}

\subsection{Positive orbifold Euler characteristic}
For the remaining Seifert manifolds the bound \(|\lambda|\le N\)
can fail. We use three fillings, so \(N=1\), and perform the
summation over the original label before rescaling the Fourier index.
Shifting that index produces a finite endpoint correction.

\begin{lemma}\label{lem:positive}
Let \(Y\) be a closed irreducible Seifert manifold that fibers over
\(S^2\) with positive orbifold Euler characteristic, as in case~(ii) of
Proposition~\ref{prop:splitting}. Then there exist an even integer
\(P>0\), an integer \(\zeta\), and a constant \(b>0\) such that, as
\(r\to\infty\) along the progression \(r\equiv3\pmod P\),
\[
  \TV_r(Y)\sim b\, r^{\zeta}.
\]
\end{lemma}
Thus for these manifolds the asymptotic formula of
Theorem~\ref{thm:main} holds with \(\ell=0\).

\begin{proof}
Positive orbifold Euler characteristic implies that there are at most
three exceptional fibers. Choose three fiber neighborhoods containing
all of them, using regular fibers as needed. Their complement is a
trivial circle bundle over a pair of pants, since the base is orientable
with boundary and the total space is oriented. Write the three
filling fractions as \(q_i/p_i\) and put
\[
 \beta=-\frac12\sum_{i=1}^3 q_i/p_i .
\]
If \(\beta=0\), there cannot be three exceptional fibers. Indeed, if
\(2\le p_1\le p_2\le p_3\), then \(\sum_i1/p_i>1\) leaves only
\((2,2,a)\) with \(a\ge2\) and \((2,3,a)\) with \(a=3,4,5\). In the first family the first two fractions sum to an integer.
In the second their sum has reduced denominator six. Neither sum
can be canceled by the third fraction.
With at most two exceptional fibers, we may assume that the third
neighborhood \(V_3\) is that of a regular fiber, so \(p_3=1\). The
first homology of the complement of the three neighborhoods is
generated by the boundary classes \(\mer_1,\mer_2,\mer_3\) and the fiber
class \(\lon\), with the single relation \(\mer_1+\mer_2+\mer_3=0\) of
the pair of pants. By the Mayer--Vietoris sequence, gluing in \(V_i\)
adds the relation \(p_i\mer_i+q_i\lon=0\). The determinant of these four
relations is
\(p_1p_2q_3+p_1q_2p_3+q_1p_2p_3=-2\beta\,p_1p_2p_3=0\), so the square
relation matrix is singular and \(H_1(Y)\) has positive rank. On the
other hand, the complement \(V'\) of the interior of \(V_1\) fibers over
a disk with at most one cone point, so it is a solid torus, as in the
proof of Proposition~\ref{prop:splitting}. By the Mayer--Vietoris
sequence, \(H_1(Y)\) is the quotient of \(H_1(\partial V_1)\cong\Z^2\) by
the primitive meridian classes of \(V_1\) and \(V'\). Two primitive
classes that differ by more than a sign are linearly independent and
give a finite quotient. Since \(H_1(Y)\) is infinite, the two meridians
agree up to sign, and
\(Y\cong S^2\times S^1\), contrary to the irreducibility of \(Y\). Thus
\(\beta\ne0\).

We work at \(r=3s\), \(s\equiv1\pmod{D'}\),
for a multiple \(D'\) of \(D\). For \(\sigma\in\{\pm1\}^3\) set
\[
 t_\sigma=\tfrac12\left(1-\sum_i\sigma_i/p_i\right),\qquad
 R_\sigma(k)=-\frac{(k-t_\sigma)^2}{\beta}.
\]
Choose \(D'\) divisible by the numerator and denominator
of \(\beta\) in lowest terms and the denominators of all coefficients
of \(R_\sigma/3\). Then \(\beta\) is a unit modulo \(s>1\) and
\eqref{eq:char} applies to \(R_\sigma(k)\).

\emph{Sum the original label.}
In the original sum, \(\J_r\) selects the odd representative of
each pair \(\{j,r-j\}\). The core states \(e_j\) of
Section~\ref{sec:tqft} satisfy \(e_{r-j}=e_j\),
whereas the auxiliary extension in \eqref{eq:modfill} satisfies
\(K_i(r-j)=-K_i(j)\). Since the sine factor also changes sign,
\(\Sp_{1j}^{-1}\prod_i K_i(j)\) is even under \(j\mapsto r-j\).
We may therefore sum over all nonzero residues and divide by two.
By \eqref{eq:finv} and Lemma~\ref{lem:poly}, for \(j\not\equiv0\pmod r\),
\[
 \Sp_{1j}^{-1}=\frac{-\ii}{\sqrt r}
 \sum_{k=1}^{r} P_1(k,r)q_r^{(1-2k)j}.
\]
The right side is zero at \(j=0\), so we may include that residue.
Insert \eqref{eq:modfill} and split the \(j\)-sum modulo \(3\) and
\(s\). Its factor modulo three for each sign triple is
\[
 B_\sigma(k)=\sum_{h\bmod3}e((1-2k)h/3)
                 \prod_i \sigma_i\Phi_i(h,\sigma_i\bmod3).
\]
The other factor is
\[
 \sum_{x\bmod s}\psi_s\bigl(\beta x^2+2(t_\sigma-k)x\bigr)
     =G_s\,\psi_s(R_\sigma(k)),\qquad
 G_s=\sum_{x\bmod s}\psi_s(\beta x^2).
\]
This is completion of the square. Since \(s\) is odd, the change
\((x,y)\mapsto(x-y,x+y)\) in \(|G_s|^2\) and character orthogonality
give \(|G_s|^2=s\). Both identities hold at \(s=1\) with \(G_1=1\).
The Gauss factor is common to all \(k,\sigma\). Thus
\begin{equation}\label{eq:positivegrid}
 |\RT_r(Y)|=\frac{3}{2r^{3/2}}|Z_r|,\qquad
 Z_r=\sum_\sigma\sum_{k=1}^{r}P_1(k,r) A_\sigma(k),\quad
 A_\sigma(k)=B_\sigma(k)\psi_s(R_\sigma(k)).
\end{equation}
Indeed the prefactor is \(s^{-3/2}\sqrt{s}/(2\sqrt r)\).

\emph{Shift the Fourier index.}
Fix \(\sigma\) and write \(t=t_\sigma\), \(a=\lceil t\rceil\).
Since \(B_\sigma\) has period three and \(\psi_s(R_\sigma(k))\)
has period \(s\), \(A_\sigma\) has period \(r\), whereas
\(P_1(k+r,r)=P_1(k,r)+r\). Reindexing gives
\[
 \sum_{k=1}^r P_1(k,r)A_\sigma(k)
 =\sum_{t\le k<t+r}P_1(k,r)A_\sigma(k)
 +r\left(\sum_{a\le k\le0}A_\sigma(k)
       -\sum_{1\le k<a}A_\sigma(k)\right).
\]
Here \(-1\le t\le2\), so the correction involves at most two fixed
indices, even at \(r=3\). By \eqref{eq:char},
\[
 A_\sigma(k)=B_\sigma(k)e(-R_\sigma(k)/3)e(R_\sigma(k)/r).
\]
The first two factors do not depend on \(r\), since \(\Phi_i\) is
independent of \(s\), and they have period \(D'\) in \(k\), since
\(D'R_\sigma/3\) has integral coefficients. Thus each term of the
correction is \(c\,r\,e(\Upsilon/r)\) with \(\Upsilon=R_\sigma(k)\in\Q\)
and \(c\in\C\) independent of \(r\).

In the
shifted sum put \(u=\tau(k-t)\), \(y=u/r\), with \(\tau t\in\Z\)
and \(\tau\) a positive integer. As \(k\) runs over the integers with
\(t\le k<t+r\), the integer \(u\) runs over \(0\le u<\tau r\) subject to
\(u\equiv-\tau t\pmod\tau\). Thus \(y\) runs over the grid
\(\mathcal G_r([0,\tau))\) of the box \([0,\tau)\), whose left endpoint
is included and whose right endpoint is omitted, restricted by this
congruence. This holds also when \(t\le0\). The final
factor of \(A_\sigma(k)\) is \(e(-ry^2/(\beta\tau^2))\).
As in Proposition~\ref{prop:grid}, the congruence on \(u\) and the
periodic coefficients are finite character sums, and
\(P_1(t+ry/\tau,r)\) is polynomial in \(r,y\). Consequently there is a
sum \(\widetilde Z_r\) as in Theorem~\ref{thm:dichotomy}, with \(d=1\)
and with \(E\) the set of the numbers \(R_\sigma(k)\) at the indices
\(k\) of the corrections (coefficients of equal numbers are added),
such that \(\widetilde Z_r=Z_r\) for every
positive integer \(r\equiv3\pmod{3D'}\).

\emph{Conclusion.}
By \eqref{eq:positivegrid} and \(\TV_r(Y)=|\RT_r(Y)|^2\), we have
\(\TV_r(Y)=\tfrac94\,r^{-3}|\widetilde Z_r|^2\) for every positive
integer \(r\equiv3\pmod{3D'}\), including \(r=3\). This is the
hypothesis of Lemma~\ref{lem:nonvanishing} with \(c_0=3/2\),
\(\vartheta=-3/2\) (so \(2\vartheta=-3\in\Z\)) and \(P'=3D'\), which
is even since
\(D=6\operatorname{lcm}_ip_i\) divides \(D'\). The decomposition of \(Y\)
is as in Theorem~\ref{thm:glue}: one Seifert piece over \(S^2\) with the
three fillings \(q_i/p_i\), where \(p_i=1\) for a regular fiber, and the
formula used above is the one-vertex case of that theorem with \(n=3\).
Lemma~\ref{lem:nonvanishing} gives the assertion, with \(\ell=0\)
since \(d=1\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
First let \(X\) be closed and connected. By Theorem~\ref{thm:gromov}(a)
each prime summand has zero simplicial volume. A reducible prime is
\(S^2\times S^1\), with invariant one. Every other summand is an
irreducible graph manifold \(Y\) by geometrization, so one of the two
cases of Proposition~\ref{prop:splitting} holds. In case~(i) the
decomposition is one as in Theorem~\ref{thm:glue}, and
Proposition~\ref{prop:grid} together with
\(\TV_r(Y)=|\mathcal C_r(Y)|^2\) gives
\(\TV_r(Y)=c_0^2r^{2\vartheta}|Z_r|^2\) for every positive integer
\(r\equiv3\pmod{3D}\), where \(2\vartheta\in\Z\); since \(3D\) is even,
Lemma~\ref{lem:nonvanishing} applies with \(P'=3D\). In case~(ii)
Lemma~\ref{lem:positive} applies. Either way we obtain the leading term
of \(\TV_r(Y)\).
All progressions contain three. Take an even common multiple of their
periods and multiply the asymptotics, including a factor
\(\eta_r^{-2}\sim r^3/(16\pi^2)\) per connected sum by
Theorem~\ref{thm:DK}(b). Disjoint unions are handled by multiplicativity
and additivity of simplicial volume. This proves the closed assertion
and hence the polynomial lower bound.

For toroidal boundary, fill all boundary tori. By
Theorem~\ref{thm:gromov}(b) the resulting closed manifold has zero
simplicial volume, and by Theorem~\ref{thm:DK}(c) its lower bound
holds for \(X\). Thus \(\LTV(X)\ge0\) since \((\log r)/r\to0\).
Theorem~\ref{thm:DK}(a) gives the reverse inequality.
\end{proof}

\subsection{Non-triviality of the Kauffman bracket skein module}
We now prove Corollary~\ref{cor:skein}. The Turaev--Viro lower bound of
Theorem~\ref{thm:main} gives infinitely many nonzero quantum evaluations.
These evaluations detect the empty link, and show that it does not vanish
in the Kauffman bracket skein module \(\KBS(X;\Q(A))\) with coefficients
in the field of rational functions in the skein parameter \(A\).

\begin{proof}[Proof of Corollary~\ref{cor:skein}]
We deduce the corollary from Theorem~\ref{thm:main}, first for closed
connected manifolds and then in general.

\emph{Closed connected manifolds.}
Suppose that \(X\) is connected and closed. Let \(\mathcal U\)
be the set of primitive roots of unity of order \(2r\) for odd
\(r\ge3\). The evaluation map of
\cite[Theorem~2]{GM}, defined for closed connected oriented
three-manifolds and used
in \cite[Section~9, Theorem~9.1]{DKS}, sends a skein to its
\(\mathrm{SO}(3)\) evaluations on \(\mathcal U\), modulo equality
outside a finite set. Rational functions act by pointwise evaluation
outside their poles.

The image of the empty link at the root
\(A_r=\exp(\pi\ii/r)\in\mathcal U\) is the invariant \(\RT_r(X)\) at
the skein parameter \(A_r\), up to an invertible normalization of the
closed invariant. Up to this nonzero factor, its squared modulus is
\(\TV_r(X)\) by the identity
\(\TV_r=|\RT_r|^2\) for closed manifolds (Section~\ref{sec:tqft};
\cite{Roberts}). By Theorem~\ref{thm:main} it is
nonzero for infinitely many distinct \(A_r\). Thus the image of the empty
link is nonzero.

\emph{Toroidal boundary.}
If \(X\) has toroidal boundary, fill every boundary torus to obtain a
closed manifold \(Y\). Its simplicial volume is still zero by
Theorem~\ref{thm:gromov}(b). The inclusion induces a map of skein
modules sending the empty link of \(X\) to the empty link of \(Y\).

\emph{General boundary.}
For the usual relative
simplicial volume, zero volume forces each boundary component to
have zero simplicial volume. This follows from the boundary norm bound
\[
 \|\partial X\|\le4\,\|X,\partial X\| .
\]
Indeed, the boundary of a relative fundamental cycle of \(X\) is a
fundamental cycle of \(\partial X\), because the connecting homomorphism
\(H_3(X,\partial X)\to H_2(\partial X)\) carries the relative fundamental
class to the fundamental class of \(\partial X\). Its norm is at most four
times that of the relative cycle, since a three-simplex has four faces.
For a manifold with empty or toroidal boundary, the simplicial volume
defined in the introduction, which is used in
Theorems~\ref{thm:gromov} and~\ref{thm:main}, is a constant multiple of
the Gromov norm in the
form of \cite[Definition~2.1]{DK}. That norm is defined through relative
fundamental cycles \(z\)
with \(\|\partial z\|\le\epsilon\), in the limit \(\epsilon\to0\). It is
therefore at least the usual relative simplicial volume, and the two
vanish together: if relative fundamental cycles have norms tending to
zero, then so do their boundaries, by the bound just proved.
A closed orientable surface has zero simplicial volume only if its genus
is at most one. The boundary components are
therefore tori and spheres.

To cap the spheres, take relative fundamental cycles with norms tending
to zero. The part of the boundary of such a cycle on each sphere is a
cycle. Cone it to an interior point of the attached ball, using a
homeomorphism to the standard ball. The cone has norm at most the norm of
that part of the boundary. Subtract these cones from the original chains.

The resulting chains represent the relative fundamental class of the
capped manifold, as can be
checked by restricting to the local orientation class at an interior
point of each component. Their norms tend to zero. The inclusion
into the capped and filled manifold carries the empty link to the
empty link.

\emph{Disconnected manifolds.}
Finally, the skein module of a disjoint union is the tensor product
over \(\Q(A)\) of the skein modules of the components: links are tuples
of links, and the relations can be
applied in individual components. A tensor product of nonzero
empty-link classes over a field is nonzero. In every case the class of the
empty link is nonzero, and in particular \(\KBS(X;\Q(A))\) is non-trivial.
\end{proof}

\subsection{A lower bound for manifolds with a Dehn filling of zero
simplicial volume}
We now prove Corollary~\ref{cor:filling}. The monotonicity of \(\TV_r\)
under Dehn filling extends the lower bound
of Theorem~\ref{thm:main} to manifolds whose simplicial volume need not
vanish.

\begin{proof}[Proof of Corollary~\ref{cor:filling}]
Apply Theorem~\ref{thm:main} to \(Y\) and use the inequality
\(\TV_r(X)\ge\TV_r(Y)\) of Theorem~\ref{thm:DK}(c). This gives the
lower bound for \(\TV_r(X)\), and \(\LTV(X)\ge0\) follows as in the proof
of Theorem~\ref{thm:main}.
\end{proof}

\subsection*{Provenance and verification}
This manuscript was prepared with the assistance of an AI system.
Earlier versions underwent section-by-section review. The following
parts of the present version postdate those reviews: the derivation of
the filling coefficients from a recurrence; the finite Gauss sum for
Seifert manifolds with positive orbifold Euler characteristic; the
additional terms in Theorem~\ref{thm:dichotomy}, with the modified
growth bound and the dimension-one clause of
Proposition~\ref{vc5:exact}; the unified nonvanishing
Lemma~\ref{lem:nonvanishing}; the homological argument for
\(\beta\ne0\) in Lemma~\ref{lem:positive}; and the corrected
normalization paragraph in Section~\ref{sec:tqft}. This version was
checked by AI-assisted referee passes, and an AI system compared the
cited statements with their sources.


\begin{thebibliography}{99}
\bibitem{BP} R. Benedetti and C. Petronio,
On Roberts' proof of the Turaev--Walker theorem,
\emph{J. Knot Theory Ramifications} 5 (1996), 427--439.
\bibitem{BHMV92} C. Blanchet, N. Habegger, G. Masbaum, and P. Vogel,
Three-manifold invariants derived from the Kauffman bracket,
\emph{Topology} 31 (1992), 685--699.
\bibitem{BHMV95} C. Blanchet, N. Habegger, G. Masbaum, and P. Vogel,
Topological quantum field theories derived from the Kauffman bracket,
\emph{Topology} 34 (1995), 883--927.
\href{https://doi.org/10.1016/0040-9383(94)00051-4}{doi:10.1016/0040-9383(94)00051-4}.
\bibitem{DK} R. Detcherry and E. Kalfagianni,
Gromov norm and Turaev--Viro invariants of 3-manifolds,
\emph{Ann. Sci. ENS} 53 (2020), 1363--1391.
\href{https://arxiv.org/abs/1705.09964}{arXiv:1705.09964}.
\bibitem{DKY} R. Detcherry, E. Kalfagianni, and T. Yang,
Turaev--Viro invariants, colored Jones polynomials, and volume,
\emph{Quantum Topol.} 9 (2018), 775--813.
\href{https://doi.org/10.4171/QT/120}{doi:10.4171/QT/120}.
\href{https://arxiv.org/abs/1701.07818}{arXiv:1701.07818}.
\bibitem{DKM} R. Detcherry, E. Kalfagianni, and S. Marasinghe,
Seifert cobordisms and the Chen--Yang volume conjecture,
\href{https://arxiv.org/abs/2505.01546v2}{arXiv:2505.01546v2}.
\bibitem{DKS} R. Detcherry, E. Kalfagianni, and A. S. Sikora,
Kauffman bracket skein modules of small 3-manifolds,
\emph{Adv. Math.} 467 (2025), Paper No.~110169.
\href{https://arxiv.org/abs/2305.16188v3}{arXiv:2305.16188v3}.
\bibitem{GM} P. M. Gilmer and G. Masbaum,
On the skein module of the product of a surface and a circle,
\emph{Proc. Amer. Math. Soc.} 147 (2019), 4091--4106.
\bibitem{Gromov} M. Gromov,
Volume and bounded cohomology,
\emph{Inst. Hautes \'Etudes Sci. Publ. Math.} 56 (1982), 5--99.
\bibitem{Hansen} S. K. Hansen,
Reshetikhin--Turaev invariants of Seifert 3-manifolds and a rational
surgery formula,
\emph{Algebr. Geom. Topol.} 1 (2001), 627--686.
\href{https://doi.org/10.2140/agt.2001.1.627}{doi:10.2140/agt.2001.1.627}.
\bibitem{HansenAsym} S. K. Hansen,
Analytic asymptotic expansions of the Reshetikhin--Turaev invariants
of Seifert 3-manifolds for \(\mathrm{SU}(2)\),
\href{https://arxiv.org/abs/math/0510549}{arXiv:math/0510549}.
\bibitem{Hatcher} A. Hatcher, \emph{Notes on Basic 3-Manifold
Topology}, Cornell lecture notes.
\url{https://pi.math.cornell.edu/~hatcher/3M/3M.pdf}.
\bibitem{KMW} E. Kalfagianni, S. Marasinghe, and K. H. Wong,
Asymptotics of Turaev--Viro invariants and
\(\mathrm{PSL}(2,\C)\)-representation volumes,
\href{https://arxiv.org/abs/2612.03121v1}{arXiv:2612.03121v1}.
\bibitem{Liu} Y. Liu, On Hempel pairs and Turaev--Viro invariants,
\href{https://arxiv.org/abs/2303.14775v2}{arXiv:2303.14775v2}.
\bibitem{MorganTian} J. Morgan and G. Tian,
\emph{The Geometrization Conjecture},
Clay Mathematics Monographs 5, American Mathematical Society, 2014.
\bibitem{Murakami} Y. Murakami,
A framework for proving quantum modularity: Application to Witten's
asymptotic expansion conjecture,
\href{https://arxiv.org/abs/2508.21710}{arXiv:2508.21710}.
\bibitem{RT} N. Reshetikhin and V. G. Turaev,
Invariants of 3-manifolds via link polynomials and quantum groups,
\emph{Invent. Math.} 103 (1991), 547--597.
\bibitem{Roberts} J. Roberts,
Skein theory and Turaev--Viro invariants,
\emph{Topology} 34 (1995), 771--787.
\bibitem{Thurston} W. P. Thurston,
\emph{The Geometry and Topology of Three-Manifolds},
Princeton University Mathematics Department lecture notes, 1979.
\bibitem{Turaev} V. G. Turaev,
\emph{Quantum Invariants of Knots and 3-Manifolds},
de Gruyter Studies in Mathematics 18, Walter de Gruyter, 1994.
\bibitem{TV} V. G. Turaev and O. Ya. Viro,
State sum invariants of 3-manifolds and quantum \(6j\)-symbols,
\emph{Topology} 31 (1992), 865--902.
\end{thebibliography}
\end{document}